\documentclass[11pt]{amsart}
\newcommand{\postingdate}{December 22, 2026}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools}
\usepackage[margin=1in]{geometry}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}{Proposition}[section]
\newcommand{\Q}{\mathbb Q}
\newcommand{\A}{\mathbb A}
\newcommand{\F}{\mathbb F}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\GSpin}{\mathrm{GSpin}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\Rea}{\operatorname{Re}}
\newcommand{\eps}{\varepsilon}
\newcommand{\ph}{\varphi}
\newcommand{\wt}{\widetilde}
\newcommand{\EE}{\mathbb E}
\newcommand{\OO}{\mathcal O}
\newcommand{\fp}{\mathfrak p}
\newcommand{\fq}{\mathfrak q}
\newcommand{\fa}{\mathfrak a}
\newcommand{\fb}{\mathfrak b}
\newcommand{\fc}{\mathfrak c}
\newcommand{\fj}{\mathfrak j}
\title[The Kim--Sarnak exponent $7/64$ is never attained for $\mathrm{GL}(2)$ over $\mathbb{Q}$]{\boldmath The Kim--Sarnak exponent $7/64$ is never attained for $\mathrm{GL}(2)$ over $\mathbb{Q}$}
\author{Dakota Charles Baker}
\email{dcb@dakotacharlesbaker.com}
\date{Version 2, \postingdate}
\hypersetup{pdftitle={The Kim--Sarnak exponent 7/64 is never attained for GL(2) over Q},
  pdfauthor={Dakota Charles Baker},pdfsubject={Version 2, \postingdate}}

\begin{document}
\begin{abstract}
Let $\pi$ be a unitary cuspidal automorphic representation of
$\GL_2(\A_\Q)$ of arithmetic conductor $N_\pi$. We prove that its
archimedean exponent is at most $7/64-c/\log\log(e^eN_\pi)$ for an
absolute effective $c>0$, and that its exponent at each finite place
is strictly less than $7/64$. For each fixed $\pi$ the standard
Dirichlet coefficients satisfy $|\lambda_\pi(n)|=o_\pi(n^{7/64})$.
The real-place estimate uses a first moment of twists whose conductors
divide a product of prime squares and one additional prime. The finite
estimates use simultaneous large coefficients after solvable base change.
\end{abstract}
\maketitle

\section{Introduction}

For a unitary cuspidal automorphic representation $\pi$ of $\GL_2(\A_\Q)$,
let $\theta_v(\pi)$ be zero if $\pi_v$ is tempered. Otherwise its local
component is the normalized principal series induced from
$\mu_v|\cdot|_v^{t_v}$ and $\mu_v|\cdot|_v^{-t_v}$, with $\mu_v$ unitary and
$0<t_v<1/2$, and we set $\theta_v(\pi)=t_v$. In particular a discrete series
at the real place has exponent zero. We write
$L_f(s,\pi)=\sum_{n\ge1}\lambda_\pi(n)n^{-s}$, with
$\lambda_\pi(1)=1$, for the standard finite $L$-function in unitary
normalization. The arithmetic conductor of $\pi$ is
$N_\pi=\prod_pp^{a(\pi_p)}$, where $a(\pi_p)$ is the conductor exponent
of $\pi_p$.

\begin{theorem}\label{thm:real}
There is an absolute, effectively computable constant $c\in(0,7/64]$
such that every unitary cuspidal automorphic representation $\pi$ of
$\GL_2(\A_\Q)$ of arithmetic conductor $N_\pi$ satisfies
\[
 \theta_\infty(\pi)\le \frac7{64}-\frac{c}{\log\log(e^eN_\pi)} .
\]
\end{theorem}

\begin{theorem}\label{thm:finite}
For every unitary cuspidal automorphic representation $\pi$ of
$\GL_2(\A_\Q)$ and every finite prime $p$,
$\theta_p(\pi)<7/64$.
\end{theorem}

\begin{theorem}\label{thm:coeff}
For each fixed unitary cuspidal automorphic representation $\pi$ of
$\GL_2(\A_\Q)$,
\[
                   |\lambda_\pi(n)|=o_\pi(n^{7/64})
                   \qquad(n\longrightarrow\infty).
\]
\end{theorem}

Blomer and Brumley credit Kim--Sarnak with the $7/64$ bound over $\Q$ and note the unramified formulation of the original result \cite[p.~582, text and n.~1]{BB}. For every number field, every cuspidal representation of $\GL_2$ with unitary central character and every place $v$, \cite[pp.~582--583, Definition~1, (1.1) and Theorem~1]{BB} gives $\theta_v(\pi)\le7/64$. At a spherical real place this gives $\lambda\ge1/4-(7/64)^2=975/4096$.
The saving in Theorem~\ref{thm:real} depends on the
arithmetic conductor. For an exceptional spherical real component the
theorem gives
\[
 \lambda\ge\frac14-
          \left(\frac7{64}-\frac{c}{\log\log(e^eN_\pi)}\right)^2.
\]
Let $\Gamma(N)\subseteq\Gamma\subseteq\mathrm{SL}_2(\mathbb Z)$.
We realize its weight-zero cusp forms in a space in which every
cuspidal constituent has conductor dividing $N^2$. Put
$g=\operatorname{diag}(1,N)$. Then
\[
 g\Gamma(N)g^{-1}=\Gamma_0(N^2)\cap\Gamma_1(N)
                       \supseteq\Gamma_1(N^2).
\]
Indeed conjugation divides the upper-right entry by $N$ and
multiplies the lower-left entry by $N$, leaving the diagonal fixed.
Thus a cuspidal eigenfunction $f$ for $\Gamma$ gives
$F(z)=f(g^{-1}z)=f(Nz)$ for the group on the left, with the same
eigenvalue. Passing to the finite cover preserves vanishing of
constant terms, since cusp widths only increase by integral factors,
and the change of variable is a hyperbolic isometry over $\Q$.

Take $K=\prod_p K_p$ in $\GL_2(\widehat{\mathbb Z})$ defined on the
first column $(a,c')^t$ by $a\equiv1\bmod N$, $c'\equiv0\bmod N^2$.
It contains $\operatorname{diag}(1,u)$ for every
$u\in\widehat{\mathbb Z}^{\times}$. By strong approximation
\cite[(3.3), p.~310]{Casselman},
\[
 \GL_2(\A_\Q)=\GL_2(\Q)\bigl(\GL_2^+(\mathbb R)\times K\bigr).
\]
The intersection of the two factors is $g\Gamma(N)g^{-1}$, since
a positive rational determinant which is a unit everywhere finite
is one. Hence $\Phi(\gamma(x,k))=F(x\cdot i)$ is well defined for
$\gamma\in\GL_2(\Q)$, $x\in\GL_2^+(\mathbb R)$ and $k\in K$.
This identifies $(g\Gamma(N)g^{-1})\backslash\mathbb H$ with the
quotient of $\GL_2(\Q)\backslash\GL_2(\A_\Q)$
by $K$, real positive scalars and $\mathrm{SO}(2)$ on the right.
In particular $\Phi$ is square integrable modulo positive scalars.
To check cuspidality, write $n(t)$ for upper unitriangular translation
and take $m\ge1$ integral with
$\gamma^{-1}n(m\widehat{\mathbb Z})\gamma\subset K$ at the finite
places. For the constant term of $\Phi$ at $\gamma(x,k)$ use
$[0,m)\times m\widehat{\mathbb Z}$ as a fundamental domain for
$\Q\backslash\A_\Q$. By $K$-invariance this gives the average of
$F(\gamma^{-1}n(t)\gamma x\cdot i)$ over $0\le t<m$. This is zero by
cuspidality at $\gamma^{-1}\infty$, since
$\gamma^{-1}n(m)\gamma\in g\Gamma(N)g^{-1}$. For negative
determinant, replacing $\gamma$ in the conjugation by
$\operatorname{diag}(-1,1)\gamma$ just reverses the period.

Decompose first under the center, which acts here through a finite
quotient of $\widehat{\mathbb Z}^{\times}$ since scalar units
congruent to one modulo $N$ lie in $K$. Then use the discrete
cuspidal decomposition and restricted tensor products recalled in
\cite[pp.~307, 312]{Casselman}. Each nonzero projection retains the Laplace
eigenvalue and the invariances above. For its unitary representation
$\pi$ we thus have $\pi_p^{K_p}\ne0$ at every $p$. The finite
components are generic, as local components of a cuspidal
representation \cite[p.~581]{BB}. If $p\mid N$, put
$r=2\ord_p N$. For $k_p\in K_0(p^r)$, defined by $c'\equiv0\bmod p^r$,
the entry $a$ is a unit and $a^{-1}k_p\in K_p$. Thus $k_p$ acts on
a $K_p$-fixed vector by the central character $\omega_{\pi_p}(a)$.
By \cite[Theorem~1, (1.1), and the remark on pp.~306--307]{Casselman}
the conductor exponent is at most $r$. For $p\nmid N$ the vector
is spherical. This proves $N_\pi\mid N^2$.
For $\lambda<1/4$ the weight-zero Casimir relation gives
$\lambda=1/4-\theta_\infty(\pi)^2$ for either reflection parity.
The quantity $7/64-c/\log\log(e^e x)$ is nonnegative and increasing
for $x\ge1$, so replacing $N_\pi$ by $N^2$ preserves the lower bound.
The continuous spectrum is $[1/4,\infty)$ \cite[Proposition~3.1(2), p.~13]{MuellerWeyl}. Since $\Gamma$ contains $\Gamma(N)$, the weight-zero residual spectrum consists of the constants \cite[\S2.2, p.~11]{BSY}. The displayed bound with $N^2$ in place of $N_\pi$ therefore applies to the nonconstant spectrum.

Lee, Lee and Park \cite[\S6, Proposition~6.4 and Remark~6.1]{LeeLeePark}
show that a conjectural estimate for character-twisted sums of real
quadratic class numbers would exclude archimedean exponents above a
fixed threshold below $7/64$ for Maa{\ss} cusp forms with nontrivial
even nebentypus at sufficiently large prime level.

Yang studied relations between finite and archimedean
parameters for exceptional Maass forms. The withdrawn preprint announces
an improvement at unramified finite primes for exceptional forms
\cite[v1, pp.~1--2, Theorem~A, inequality~(2)]{Yang}, and the arXiv notice of its
second version records that the proof of Theorem B is incomplete. The argument by nonvanishing of twisted $L$-values at the real place was introduced by Luo, Rudnick and Sarnak \cite{LRS}, and Kim and Sarnak argue by nonvanishing of twisted symmetric-square $L$-functions \cite{KimSarnak}; see \cite[p.~584]{BB}. Our real-place argument uses the first
moment of the symmetric square of the determinant-normalized fourth
lift. At a prime square the associated Kloosterman function is
supported on a proper subset of the units. A positive
Rankin--Selberg majorant allows its mean absolute value to be used.
For the finite-place proof we use towers in which one prime splits
completely or a prescribed finite set of primes has bounded residue
degrees. This supplies many large coefficients of one base-changed
$L$-function. Their reductions give the distinct dilations needed in a
Kloosterman moment estimate.

Version~2 writes out in full several proofs that Version~1 gave in
condensed form: the local comparison and the conductor bound for the
fourth lift (Proposition~\ref{prop:compare}), the proof of
Lemma~\ref{lem:classes}, the first bound in \eqref{eq:absmoment}
(Lemma~\ref{lem:logder}) and the local identities behind the summation
formula \eqref{eq:sum} (Lemma~\ref{lem:localsum}). No theorem has
changed, and the lemmas of Version~1 are unchanged in content.
Proposition~\ref{prop:compare} and Lemmas~\ref{lem:logder}
and~\ref{lem:localsum} state claims made in the text of Version~1,
and Proposition~\ref{prop:compare} also states the explicit bound
$N_\Pi\le N_\pi^{24}$ that its proof gives;
Lemma~\ref{lem:logder} lists among its hypotheses the cuspidality of
$\Pi$, which its proof uses. The hypotheses of Lemma~\ref{lem:targets},
given in Version~1 by reference to Section~\ref{sec:summation}, are now
listed in the lemma. Theorems and
the lemmas of Version~1 keep their numbers; equation numbers have
changed.

\section{The real-place argument}
\label{sec:real}

Assume $\theta=\theta_\infty(\pi)>0$ throughout this section until
the final tempered case.

\subsection{The fourth lift and the finite zero}
Write $\omega$ for the central character of $\pi$ and put
\[
      \Pi=\Sym^4\pi\otimes\omega^{-2},\qquad
      \mathcal G=L(s,\Pi,\Sym^2),\qquad
      \mathcal B=L(s,\Pi\times\wt\Pi).
\]
Kim and Shahidi \cite[pp.~177--178]{KimShahidi} define the lift at every place and record the automorphy of $\Sym^4\pi$. Their $A^4(\pi)$ is $\Sym^4\pi\otimes\omega^{-1}$, so $\Pi=A^4(\pi)\otimes\omega^{-1}$. Since $\omega$ is unitary, the decompositions in \cite[\S\S3.1--3.3, pp.~180--181, and Theorem~3.3.7, p.~185]{KimShahidi} give a unitary isobaric representation. On a two-dimensional parameter $V$, the representation $\Sym^4 V\otimes(\det V)^{-2}$ is self-dual and has determinant one. This gives the asserted normalization at the real and unramified places and the global self-duality and central character.
The degrees of $\mathcal G$ and $\mathcal B$ are 15 and 25. The real
parameters of $\Pi$ are
$-4\theta,-2\theta,0,2\theta,4\theta$ with trivial signs. The common character
of the two inducing characters cancels under determinant normalization.
Each of the two functions contains the factor
$\Gamma_{\mathbb R}(s-8\theta)$ at infinity, where
$\Gamma_{\mathbb R}(s)=\pi^{-s/2}\Gamma(s/2)$.
We use $8\theta_v(\pi)\le7/8$ at finite places as well as at infinity.

We recall the comparison that also gives polynomial conductor control.
The adjoint lift $A_\pi=\Sym^2\pi\otimes\omega^{-1}$ is automorphic
on $\GL_3$ by \cite[Theorem~9.3 and \S3.7]{GJ}, and its component at
every place is the local lift of the component of $\pi$
\cite[(3.6)]{GJ}.
For the local normalization see \cite[Definition~3.1.3,
Propositions~3.2--3.3 and \S3.5]{GJ}.
Here and below one can first normalize unitary central characters
to be trivial on the positive real norm factor and then translate
$s$ by the corresponding imaginary shifts.
For local pair factors see \cite[\S0.1, p.~368, pointing to \S\S8--9]{JPSS} and the
compatibility of pair factors with local Langlands recalled in
\cite[pp.~1--2]{CST}. For a representation or a pair, $a(\cdot)$
denotes the exponent of its conductor, read off from the
$\eps$-factor with respect to an unramified additive character. The
same letter denotes the conductor exponent of a Frobenius-semisimple
Weil--Deligne representation \cite[Definition~2.3, Example~2.5 and
Lemma~3.2]{BP}. The local Langlands correspondence preserves
$\eps$-factors of pairs \cite[p.~2]{CST}, so it preserves these
exponents, also for a single representation, paired with the trivial
character.

\begin{proposition}\label{prop:compare}
For every prime $p$,
\[
 L(s,A_{\pi,p}\times A_{\pi,p})=L(s,\Pi_p)L(s,A_{\pi,p})\zeta_p(s),
\]
and the same identity holds for the archimedean factors, with
$\Gamma_{\mathbb R}(s)$ in place of $\zeta_p(s)$. The conductors satisfy
$N_{A_\pi\times A_\pi}=N_\Pi N_{A_\pi}$, and $N_\Pi\le(2N_\pi)^{C}$ for
an absolute constant $C$; in fact $N_\Pi\le N_\pi^{24}$.
\end{proposition}

\begin{proof}
Write $A=A_\pi$, $\theta_p=\theta_p(\pi)$ and $\alpha=|\cdot|$; as throughout this section, $\theta=\theta_\infty(\pi)>0$.

\emph{Good primes.} Let $S_0$ consist of $2$, $3$ and the primes at
which $\pi$ ramifies. For $p\notin S_0$ the component $\pi_p$ is
unramified, with Satake parameters $\alpha_p,\beta_p$, and $A_p$ and
$\Pi_p$ are unramified with parameters $(\alpha_p/\beta_p)^k$ for
$|k|\le1$ \cite[\S3.5]{GJ} and for $|k|\le2$, as recalled above. The
nine products of two parameters of $A_p$ are the parameters of
$\Pi_p$, those of $A_p$, and $1$. Hence the identity holds at $p$
\cite[(3.6)]{HT}.

\emph{Poles of the local factors.} For $p\in S_0$, and for $p=\infty$ with
$\Gamma_{\mathbb R}$ in place of $\zeta_p$, put
\[
 R_p(s)=\frac{L(s,A_p\times A_p)}{L(s,\Pi_p)L(s,A_p)\zeta_p(s)},
 \qquad R(s)=R_\infty(s)\prod_{p\in S_0}R_p(s).
\]
By the explicit description of the local lift
\cite[Proposition~3.3 and its proof, and \S3.4]{GJ}, $A_p$ is a principal
series induced from unitary characters, a Steinberg representation, a
representation induced from a unitary tempered representation and a
unitary character, or supercuspidal with trivial central character,
unless $\pi_p=\pi(\mu\alpha^{t},\mu\alpha^{-t})$ is a complementary
series. In the first cases $A_p$ is tempered. In the last case
$t=\theta_p\le7/64<1/4$ and $A_p=\mathrm{Ind}(\alpha^{2t},1,\alpha^{-2t})$.
For tempered generic representations the local pair factor is
holomorphic in $\Rea s>0$, and for principal series induced from
characters it is the product of the factors of the products of the
inducing characters \cite[\S8.4, Proposition, pp.~451--452, and \S9.4, Proposition, (3)--(4), p.~458]{JPSS}.
Hence the poles of $L(s,A_p\times A_p)$ have real part at most
$4\theta_p\le7/16$. The cuspidal constituents of $\Pi$ and of $A$ have
degree at most five, so the roots of their local factors at $p$ have
absolute value at most $p^{1/2-1/26}$ \cite[(3.2)--(3.3)]{HT}. At the
real place $\pi_\infty$, $A_\infty$ \cite[\S3.4]{GJ} and $\Pi_\infty$ are
principal series of the characters $\mathrm{sgn}^{a}\alpha^{\pm\theta}$,
$\alpha^{e}$ with $e\in\{0,\pm2\theta\}$, and $\alpha^{e}$ with
$e\in\{0,\pm2\theta,\pm4\theta\}$. The archimedean factor of a pair is
that of the tensor product of the Langlands parameters
\cite[\S2, Theorem~2.1(ii)--(iii) and Theorem~2.3, and \S16]{JacquetArch}, so every factor
$\Gamma_{\mathbb R}(s+e)$ occurring in $R_\infty$ has $|e|\le4\theta$.
Therefore every zero and every pole of $R$ has real part at most
$1/2-1/26$.

\emph{The functional equation of $R$.} By \cite[\S\S3.1--3.2,
(3.8)]{HT}, applied constituent by constituent, each of
$L(s,A\times A)$, $L(s,\Pi)$, $L(s,A)$ and $\zeta(s)$, multiplied by its
archimedean factor, by the power $N^{s/2}$ of its conductor and by a
power of $s(s-1)$, is entire, no constituent pair being an imaginary norm twist of a dual pair since all constituents have real archimedean parameters with trivial signs, and equals a constant of modulus one
times the same expression for the contragredient at $1-s$. As $A$ and
$\Pi$ are self-dual, these are the same functions. By the identity at
good primes, the quotient of the first by the product of the other
three is $c_R^{s/2}R(s)$, up to powers of $s(s-1)$, where
$c_R=N_{A\times A}/(N_\Pi N_A)$. These powers are invariant under
$s\mapsto1-s$, so
\begin{equation}\label{eq:quotientFE}
 R(s)=W c_R^{1/2-s}R(1-s),\qquad |W|=1 .
\end{equation}
The left side has all its zeros and poles in $\Rea s\le1/2-1/26$ and
the right side in $\Rea s\ge1/2+1/26$. Hence $R$ is entire and has no
zeros.

\emph{Separation.} Suppose $R_p\ne1$ for some $p\in S_0$. Then
$R_p(s)=P(p^{-s})/P'(p^{-s})$ with coprime polynomials $P,P'$ of
constant term one, not both constant, and a root $x_0$ of $PP'$ gives
a zero or a pole of $R_p$, of one fixed order, at every point of
$E=s_0+(2\pi i/\log p)\mathbb Z$, where $p^{-s_0}=x_0$. For a prime
$p'\ne p$ in $S_0$ the zeros and poles of $R_{p'}$ lie on finitely
many sets $s_1+(2\pi i/\log p')\mathbb Z$, and each of them meets $E$
in at most one point. Indeed two common points would give
$k\log p'=k'\log p$ with integers $k\ne0$ and $k'$, so $p'^{k}=p^{k'}$,
which is impossible. The zeros and poles of $R_\infty$ lie on finitely
many sets $\{-e-2n:n\ge0\}$, each of a single imaginary part, so they
meet $E$ in finitely many points. Thus $R$ has a zero or a pole at all
but finitely many points of $E$, a contradiction. Hence $R_p=1$ for
every $p\in S_0$: the finite factors, normalized to have constant term
one, agree. Now $R_\infty=R$ is an entire quotient, without zeros, of
products of factors $\Gamma_{\mathbb R}(s+e)$. Cancel the common factors
and suppose a shift $e$ remains; choose one with $\Rea(-e)$ largest. A
factor $\Gamma_{\mathbb R}(s+e')$ has a pole at $-e$ only if $e'=e-2n$
with $n\ge0$, and then $n=0$ by the choice of $e$. So $R_\infty$ has a
zero or a pole at $-e$, which is impossible. Hence $R_\infty=1$, and
comparing gamma poles with multiplicities in this way gives the
archimedean identity.

\emph{Conductors.} Now \eqref{eq:quotientFE} gives $Wc_R^{1/2-s}=1$ for
all $s$, so $c_R=1$ and $N_{A\times A}=N_\Pi N_A$. Comparing $p$-adic
valuations, $a(A_p\times A_p)=a(\Pi_p)+a(A_p)$ for every $p$.

For Frobenius-semisimple Weil--Deligne representations $\rho$ and
$\rho'$ of the Weil group of $\Q_p$ we use
\begin{equation}\label{eq:tensorcond}
 a(\rho\otimes\rho')\le\dim\rho'\cdot a(\rho)+\dim\rho\cdot a(\rho') .
\end{equation}
To prove it, write $\rho=\bigoplus_k\sigma_k\otimes\mathrm{sp}(n_k)$
and $\rho'=\bigoplus_l\sigma'_l\otimes\mathrm{sp}(m_l)$ with Weil
representations $\sigma_k$ and $\sigma'_l$ \cite[\S3.1]{BP}. Let $I$ be
the inertia group and put $X_k=\dim\sigma_k$, $x_k=\dim\sigma_k^{I}$,
$Y_l=\dim\sigma'_l$, $y_l=\dim{\sigma'_l}^{I}$ and
$w_{kl}=\dim(\sigma_k\otimes\sigma'_l)^{I}$, so that $w_{kl}\ge x_ky_l$.
By \cite[Lemma~3.2]{BP}, $a(\rho)=\sum_k\bigl(n_ka(\sigma_k)+(n_k-1)x_k\bigr)$,
and similarly for $\rho'$. By \cite[Lemma~3.3]{BP} the summand
$(\sigma_k\otimes\sigma'_l)\otimes\mathrm{sp}(n_k)\otimes\mathrm{sp}(m_l)$
of $\rho\otimes\rho'$ has conductor exponent
$n_km_la(\sigma_k\otimes\sigma'_l)+(n_km_l-\min(n_k,m_l))w_{kl}$.
Summing the identity of \cite[Lemma~2.7]{BP} over the ramification
filtration, with the weights of \cite[Definition~2.3 and
Example~2.5]{BP}, and discarding the nonnegative terms of positive
index gives
\[
 a(\sigma_k\otimes\sigma'_l)\le Y_la(\sigma_k)+X_ka(\sigma'_l)
   -(X_k-x_k)(Y_l-y_l)-(w_{kl}-x_ky_l).
\]
Put $n=n_k$ and $m=m_l$. Using $\min(n,m)\,w_{kl}\ge\min(n,m)\,x_ky_l$,
the exponent of the summand is at most
\[
\begin{split}
 &nm\bigl(Y_la(\sigma_k)+X_ka(\sigma'_l)\bigr)+(nm-\min(n,m))x_ky_l\\
 &\qquad\le mY_l\bigl(na(\sigma_k)+(n-1)x_k\bigr)
    +nX_k\bigl(ma(\sigma'_l)+(m-1)y_l\bigr).
\end{split}
\]
The second inequality uses $X_k\ge x_k$, $Y_l\ge y_l$ and
$nm-\min(n,m)\le2nm-n-m$, which is $nm\ge\max(n,m)$. Summing over $k$
and $l$ gives \eqref{eq:tensorcond}.

By \cite[(3.1.2) and Definition~3.1.3(iii)]{GJ}, with the trivial character and an
unramified additive character (for which $\eps(s,1,\psi)=1$), $\eps(s,A_p)=\eps(s,\pi_p\times\wt\pi_p)$,
so $a(A_p)=a(\pi_p\times\wt\pi_p)$. Passing to parameters and applying
\eqref{eq:tensorcond} twice, with $a(\wt\pi_p)=a(\pi_p)$, we obtain
\[
 a(\Pi_p)\le a(A_p\times A_p)\le6a(A_p)=6a(\pi_p\times\wt\pi_p)
   \le24a(\pi_p).
\]
Hence $N_\Pi\le N_\pi^{24}\le(2N_\pi)^{24}$.
\end{proof}

Let $\eta$ be a fixed even primitive Dirichlet character of conductor
$f\ll(2N_\pi)^{O(1)}$ supported on the bad primes, including $2,3$ and the
primes dividing $N_\pi$, and on one extra good prime. At the bad primes
take its ramification above the breaks of the local parameters involved.
The conductor bound of Proposition~\ref{prop:compare} and the fixed
dimensions bound these breaks polynomially in the level in conductor
notation. One may choose local
characters trivial on $-1$ at sufficiently large exponents, also at $2$,
and combine them by the Chinese remainder theorem. At the extra prime
one may choose its conductor exponent large enough that its restriction
to units has order greater than the degrees of the constituents of
$\Pi$. A good prime of polynomial size in $N_\pi$ suffices.

For an even primitive $\chi$ of conductor $q$ coprime to $f$, put
\[
 F_\chi(s)=L_f(s,\Pi,\Sym^2\otimes\eta\chi)
               =\sum_{n\ge1}a(n)\chi(n)n^{-s}.
\]
In degree $D=15$ write $C=f^{15}$ and let $G(s)$ denote the real gamma
factor. The completion $(Cq^D)^{s/2}G(s)F_\chi(s)$ is entire and has the
functional equation with the contragredient and root number
\begin{equation}\label{eq:root}
       u(q)\chi(C)\left(\frac{\tau(\chi)}{\sqrt q}\right)^D,
                    \qquad |u(q)|=1 .
\end{equation}
An inverse character convention changes only the unit arguments below.
For each cuspidal constituent we use the completed functional equation
\cite[Theorems 3.5 and 7.7]{Shahidi} and the twisted local comparison
\cite[Theorem 1.1 and \S2]{She}.
At primes dividing $f$ the finite factors are one and the conductor
exponents are $D\,a(\eta_p)$ by the ramification-group formula
\cite[Definition 2.3, Example 2.5 and Lemma 3.2]{BP} and the twisted
local comparison. Compare the qualitative high-ramification statement
\cite[Main Lemma 1 and its corollary]{ShahidiHR}.
For tensor products use the pair compatibility recalled in
\cite[pp.~1--2]{CST}. At a prime dividing $q$ the inducing parameters before
twisting are unramified. The local functional equation is the product of
$D$ character functional equations, and the determinant multipliers
cancel. This gives the $D$th power of the normalized Gauss sum at the
actual conductor $q$. At a prime dividing $f$ the unramified twist by
$\chi$ contributes $\chi(p)^{D\,a(\eta_p)}$, giving \eqref{eq:root}.

Here is the pole argument. For each cuspidal constituent $\sigma$ of
degree $m$, use the Siegel Levi $\GL_m\times\GL_1$ of split
$\GSpin_{2m+1}$ and the datum $\sigma\boxtimes(\eta\chi)^{-1}$.
In the dual group the Levi blocks are $A,z\,{}^tA^{-1}$, and the upper
symmetric block transforms by $B\mapsto z^{-1}AB{}^tA$.
Thus the adjoint action on the relevant unipotent radical is
$\Sym^2\otimes z^{-1}$. For the adjoint action see \cite[Theorem 2.7 and Proposition 5.6(a)]{Asgari},
\cite[\S3, p.~150]{AS} and \cite[\S2]{She}.
We use the spherical normalization in Borel's convention as explained
in \cite[remark (iii), p.~4]{Heiermann}. Equivalently, in the convention
of \cite[(11)--(12)]{AS} the scalar uses the dual action, so one takes
the contragredient of the displayed inducing datum for that calculation.
At the real place the rank-one factors are, up to nonzero constants
independent of the parameter, $\Gamma_{\mathbb R}(t)/
\Gamma_{\mathbb R}(1+t)$ by \cite[(3), p.~8]{Heiermann}.
The extra prime excludes Weyl self-association
even up to an imaginary norm twist, since the Weyl action changes the
unramified $\GL_m$ input to its dual with a ramified character twist.
For this unitary cuspidal datum, normalized on the split real center, the global standard intertwiner on $K$-finite sections is holomorphic for $\Rea s>0$ \cite[\S2, pp.~839--840, Proposition~2.1 and Corollary~2.2]{Kim99}.
Use spherical sections at spherical
places, including the real place. At each omitted finite place choose
a section supported on the open cell. In coordinates $w^{-1}n$ take
a compactly supported locally constant function of $n$ of integral one
times a fixed vector and extend by induction. The value of the local
unnormalized intertwiner at the identity is that vector, independent of
$s$. Pairing with a functional nonzero on the output extracts the
spherical ratio of the completed factors at $s$ and $1+s$. Omitted
finite factors are one. For $\Rea(1+s)>1$ the finite denominator is
regular and nonzero by the good-place majorization below and absolute
convergence of the Rankin--Selberg self-product there. The Satake
multiset of each constituent at a good place is a submultiset of that
of $\Pi$, so the same majorization applies to its symmetric square.
The archimedean poles of the denominator would
have real part at most $-1+8\theta\le-1/8$ in the $s$ variable. It is
therefore regular and nonzero there as well. This proves holomorphy of
the numerator in the right half-plane. The contragredient argument and
the functional equation cover the remaining half-plane.

For an isobaric sum use
$\Sym^2(\bigoplus_i V_i)=\bigoplus_i\Sym^2 V_i\oplus
\bigoplus_{i<j}V_i\otimes V_j$ and Rankin--Selberg theory for the
cross terms. For irreducible unitary cuspidal inputs the completed
pair is entire unless one input is a norm twist of the dual of
the other. For a dual pair its only poles are simple at $0$ and $1$
\cite[Appendix, Corollary, p.~667]{MW}. A norm twist translates
these poles. The extra prime rules out those poles. The same
argument using only Rankin--Selberg for the analytic continuation
applies to $L_f(s,\Pi\times\wt\Pi\otimes\eta\chi)$, with $D=25$ and
$C=f^{25}$.
For the symmetric-square factors we use meromorphic finite order for the adjoint constituents of a maximal Levi \cite[\S4.1, pp.~9--10]{LapidSurvey}. For the Rankin--Selberg pairs we use order one of the pole-cleared completions \cite[pp.~1 and~8, (3.8)]{HT}, with central characters normalized as above.
After the preceding pole exclusions, division by the archimedean
gamma factors gives entire finite parts of finite order.
Absolute convergence on a right outer line and the functional
equation with Stirling's estimate on a left outer line give
polynomial bounds there. Phragm\'en--Lindel\"of gives polynomial
growth throughout each fixed strip. The real gamma
factor has a pole at $8\theta$, so in either degree
\begin{equation}\label{eq:forcedzero}
                           F_\chi(8\theta)=0 .
\end{equation}

\subsection{A positive majorant in residue classes}
Let $b(n)$ be the coefficients of the good-prime product of
$L_f(s,\Pi\times\wt\Pi)\zeta(s)^{15}$. Schur polynomial Cauchy
identities give nonnegative coefficients for the local Rankin--Selberg
self-product. At a tempered prime the degree-15 coefficients are
bounded by $d_{15}(p^j)$, where $d_m$ is the $m$-fold divisor function.
At a complementary prime the normalized parameters of $\Pi$ are positive,
and the symmetric square is a subproduct of the tensor square with
positive local coefficients. Consequently $|a(n)|\le b(n)$ in both
degrees, and
\begin{equation}\label{eq:localmaj}
       b(p^j)\le d_{40}(p^j)p^{7j/8}.
\end{equation}

Here and below $Q$ denotes a large parameter, chosen in
Section~\ref{subsec:choice}.

\begin{lemma}\label{lem:classes}
Put $\mathcal H=3N_\pi$, with $\theta_\infty(\pi)>0$. There are absolute
effective constants $A$ and $\delta>0$, with $A$ fixed first, for which
the following holds. Let $B\le Q^\delta$ be supported on good primes,
$M\mid B$, and let $U$ be a set of primes dividing $B$ and prime to $M$.
For $x\ge Q^{1/2}$ and $(v,M)=1$,
\begin{equation}\label{eq:classes}
\begin{split}
 \sum_{\substack{n\le x,\ n\equiv v\bmod M\\ p\mid n\ (p\in U)}} b(n)
 &\ll \mathcal H^A\log^A(2x)\frac{x}{\ph(M)}
                   \prod_{p\in U}(A p^{-1/8})
       +\mathcal H^A B^A x^{3/4}.
\end{split}
\end{equation}
Also $\sum_{n\le x}b(n)\ll\mathcal H^Ax\log^A(2x)$ for $x\ge1$.
\end{lemma}

\begin{proof}
The argument works for every fixed $0<\delta\le1/2$, with $A$
independent of $\delta$. Let $A_0,A_1,\dots$ denote absolute effective
constants.

\emph{The smooth majorant.} Fix a smooth function $\Phi$ on $[0,\infty)$
with $0\le\Phi\le1$, $\Phi=1$ on $[0,1]$ and $\Phi=0$ on $[2,\infty)$.
Its Mellin transform
$\widehat\Phi(s)=\int_0^\infty\Phi(y)y^{s-1}\,dy=-s^{-1}\int_1^2\Phi'(y)y^s\,dy$
is meromorphic with only a simple pole at $s=0$. Integrating by parts
$J$ more times gives $|\widehat\Phi(s)|\le A_0(J)(1+|s|)^{-J-1}$ for
$1/2\le\Rea s\le3$, where $A_0(J)$ depends only on $\Phi$ and $J$.
Since $b\ge0$, the left side of \eqref{eq:classes} is at most
\[
 \sum_{\substack{n\equiv v\bmod M\\ p\mid n\ (p\in U)}}b(n)\Phi(n/x)
 =\frac1{\ph(M)}\sum_{\psi\bmod M}\overline{\psi(v)}\,T_\psi,
 \qquad
 T_\psi=\sum_{p\mid n\ (p\in U)}b(n)\psi(n)\Phi(n/x).
\]
For the principal character $\psi_0$, positivity gives
$0\le T_{\psi_0}\le T$, where $T=\sum_{p\mid n\ (p\in U)}b(n)\Phi(n/x)$.

\emph{The Dirichlet series.} For $\psi\bmod M$ let $\psi^*$ be the
primitive character inducing it, of conductor $m^*\mid M$. For a good
prime $p\nmid M$ let $\mathcal B_p(s,\psi)$ be the local factor at $p$
of $L(s,\Pi\times\wt\Pi\otimes\psi^*)L(s,\psi^*)^{15}$. Its reciprocal is
$\prod_{j=1}^{40}(1-\beta_j\psi(p)p^{-s})$, where the $\beta_j$ are the
twenty-five products of two parameters of $\Pi_p$ and fifteen ones, so
$|\beta_j|\le p^{7/8}$ as in \eqref{eq:localmaj}. Imposing $p\mid n$
multiplies the local factor by $1-\mathcal B_p(s,\psi)^{-1}$. Hence,
for $\Rea s>1$,
\begin{equation}\label{eq:dirichletU}
 \sum_{p\mid n\ (p\in U)}\frac{b(n)\psi(n)}{n^{s}}
 =\Lambda_\psi(s)E_\psi(s)\prod_{p\in U}\bigl(1-\mathcal B_p(s,\psi)^{-1}\bigr),
 \qquad
 \Lambda_\psi(s)=L_f(s,\Pi\times\wt\Pi\otimes\psi^*)L(s,\psi^*)^{15},
\end{equation}
where $E_\psi$ is the product of the reciprocals of the local factors
of $\Lambda_\psi$ at the bad primes and at the primes dividing $M$ but
not $m^*$. At the primes dividing $m^*$ the local factors of
$\Lambda_\psi$ are one, since $\Pi_p$ is unramified there and
$\psi^*_p$ is ramified. For $T$ the same holds with $\psi^*=1$ and with
$E$ the product over the bad primes only.

\emph{Local bounds.} At a bad prime the roots of the local factors of
$\Lambda_\psi$ have absolute value at most $p^{1-1/13}$, by
\cite[(3.2)--(3.3) and (3.7)]{HT} applied to the cuspidal constituents
of $\Pi$, which have degree at most five. Hence on $\Rea s\ge3/4$ every
reciprocal local factor in $E_\psi$, and every factor
$1-\mathcal B_p(s,\psi)^{-1}$, has absolute value at most
$(1+p^{1/4})^{40}\le2^{40}p^{10}$. Since $2^{\omega(m)}\le m$, this gives
\[
 |E_\psi(s)|\le(6N_\pi M)^{50}\le(2\mathcal HB)^{50},
 \qquad
 \prod_{p\in U}\bigl|1-\mathcal B_p(s,\psi)^{-1}\bigr|\le B^{50}
 \qquad(\Rea s\ge3/4).
\]
Let $r=\min\{1/8,1/\log(2x)\}$. On the circle $|s-1|=r$ we have
$\Rea s\ge7/8$, so $|E(s)|\le(2\mathcal H)^{50}$ there. For $p\in U$ we
have $p\le B\le Q^\delta\le x^{2\delta}$, so $p^{r}\le e^{2\delta}\le e$.
Expanding the product and using $(1+y)^{40}-1\le40y(1+y)^{39}$, we
obtain on this circle
\[
 \bigl|1-\mathcal B_p(s,\psi_0)^{-1}\bigr|
 \le(1+p^{7/8-1+r})^{40}-1\le(1+ep^{-1/8})^{40}-1\le A_1p^{-1/8},
 \qquad A_1=40e(1+e)^{39}.
\]

\emph{Analytic properties of $\Lambda_\psi$.} By \cite[\S\S3.1--3.2,
(3.8)]{HT}, applied constituent by constituent, the function
$(s(s-1))^{R_\psi}q_\psi^{s/2}G_\psi(s)\Lambda_\psi(s)$ is entire of order
one, and it equals a constant of modulus one times the same function
for $\overline{\psi}$ at $1-s$. Here
$G_\psi(s)=\prod_{k=1}^{40}\Gamma_{\mathbb R}(s+\mu_k)$, where each $\mu_k$ is
$e_i-e_j+a$ or $a$, with $e_i,e_j\in\{0,\pm2\theta,\pm4\theta\}$ and
$\psi^*(-1)=(-1)^a$. Thus all $\mu_k$ lie in $[-7/8,15/8]$, and the same
$G_\psi$ serves for $\overline\psi$. The conductor satisfies
$q_\psi\le N_\Pi^{10}(m^*)^{40}$. Indeed, at a bad prime the exponent is
$a(\Pi_p\times\wt\Pi_p)\le10a(\Pi_p)$ by \eqref{eq:tensorcond}, and at a
prime dividing $m^*$ it is at most $40a(\psi^*_p)$, by
\eqref{eq:tensorcond} for the pair and directly for $L(s,\psi^*)^{15}$. By
Proposition~\ref{prop:compare}, $q_\psi\le(2\mathcal H)^{A_2}B^{40}$. If
$\psi^*\ne1$, then $\psi^*$ ramifies at a good prime at which every
constituent of $\Pi$ is unramified, so no pair in $\Lambda_\psi$ is a
norm twist of a dual pair, $R_\psi=0$, and $\Lambda_\psi$ is entire
\cite[Appendix, Corollary, p.~667]{MW}. If $\psi^*=1$, the constituents
have real archimedean parameters, which excludes imaginary norm twists,
so the only pole in $\Rea s>0$ is at $s=1$, of order $R_\psi\le40$.

\emph{A bound in vertical strips.} Put
$F_\psi(s)=(s(s-1))^{R_\psi}\Lambda_\psi(s)(s+2)^{-2R_\psi-60}$. Since
$1/G_\psi$ is entire, $F_\psi$ is holomorphic and of finite order on
$-1\le\Rea s\le2$. On $\Rea s=2$ the Euler product gives
$|\Lambda_\psi(s)|\le\zeta(9/8)^{40}\zeta(14/13)^{40}$, by the bounds on
the roots at good and at bad primes. On $\Rea s=-1$ the functional
equation gives
$|\Lambda_\psi(s)|=q_\psi^{3/2}|G_\psi(1-s)/G_\psi(s)||\Lambda_{\overline\psi}(1-s)|$,
and Stirling's formula, uniformly for the $\mu_k$ in the compact range
above, gives $|G_\psi(1-s)/G_\psi(s)|\le A_3(1+|s|)^{60}$ there. Since
$|s(s-1)|\le2|s+2|^2$ and $1+|s|\le3|s+2|$ on both lines, $F_\psi$ is
at most $A_4q_\psi^{3/2}$ on both lines, and by Phragm\'en--Lindel\"of
throughout the strip. Hence, for $3/4\le\Rea s\le2$,
\begin{equation}\label{eq:stripbound}
 |\Lambda_\psi(s)|\le A_4q_\psi^{3/2}\,|s+2|^{2R_\psi+60}\,|s(s-1)|^{-R_\psi}.
\end{equation}

\emph{The contour shift.} By Mellin inversion and \eqref{eq:dirichletU},
\[
 T_\psi=\frac1{2\pi i}\int_{(2)}\Lambda_\psi(s)E_\psi(s)
   \prod_{p\in U}\bigl(1-\mathcal B_p(s,\psi)^{-1}\bigr)\widehat\Phi(s)x^s\,ds .
\]
Move the line to $\Rea s=3/4$. By \eqref{eq:stripbound} and the local
bounds the integrand grows at most polynomially in the strip, while
$\widehat\Phi$ decays rapidly, so the horizontal integrals tend to zero.
The only possible pole is at $s=1$, when $\psi^*=1$. By
\eqref{eq:stripbound}, the local bounds and the decay of $\widehat\Phi$
with $J=141$, the integral over $\Rea s=3/4$ is at most
$A_5q_\psi^{3/2}(2\mathcal HB)^{100}x^{3/4}\le(\mathcal HB)^{A_6}x^{3/4}$.
The same holds for $T$, which in addition has the residue at $s=1$. On
the circle $|s-1|=r$ we have $|x^s|\le x^{1+r}\le ex$, $|s|\ge7/8$ and
$|s+2|\le4$, and $1/r\le12\log(2x)$ for $x\ge1$. By Cauchy's estimate,
\eqref{eq:stripbound} with $q_1=N_{\Pi\times\wt\Pi}\le(2\mathcal H)^{A_2}$,
and the bounds on the circle, this residue is at most
\[
 r\max_{|s-1|=r}\Bigl|\Lambda_{\psi_0}(s)E(s)
   \prod_{p\in U}\bigl(1-\mathcal B_p(s,\psi_0)^{-1}\bigr)\widehat\Phi(s)x^s\Bigr|
 \le\mathcal H^{A_7}\log^{39}(2x)\,x\prod_{p\in U}(A_1p^{-1/8}).
\]

\emph{Conclusion.} Divide by $\ph(M)$ and add the $\ph(M)-1$
nonprincipal terms. This gives \eqref{eq:classes} with
$A=\max(A_1,A_6,A_7,39)$. For $M=1$ and $U=\varnothing$ we have
$T\ge\sum_{n\le x}b(n)$, and the same bounds give
$\sum_{n\le x}b(n)\ll\mathcal H^{A}x\log^{A}(2x)$ for every $x\ge1$,
since the circle bound used $Q$ only through the primes in $U$. The
constants are effective. They come from $\Phi$, Stirling's formula on
compact parameter ranges, Phragm\'en--Lindel\"of, the values of $\zeta$
above and Proposition~\ref{prop:compare}.
\end{proof}

\subsection{Fourier averages on prime squares}
For $(z,m)=1$ set $e_m(t)=\exp(2\pi i t/m)$ and
\[
 K_D(z;m)=m^{-(D-1)/2}
   \sum_{\substack{x_1,\ldots,x_D\bmod m\\x_i\in(\mathbb Z/m)^\times\\
                   x_1\cdots x_D=z}}e_m(x_1+\cdots+x_D).
\]
Set $K_D(z;m)=0$ on nonunits. At a prime $r$, Deligne's bound is
$|K_D(z;r)|\le D$ \cite[(7.1.3), Theorem~7.4]{Deligne}.

\begin{lemma}\label{lem:local}
If $p\equiv1\bmod D$ and $p\nmid D$, then $K_D(z;p^2)$ on units is
supported where $z\bmod p$ is a $D$th power. Its absolute value is at
most $D$, its mean square on units is $1$, and its mean absolute
value on units is at most $D^{-1/2}$.
\end{lemma}

\begin{proof}
Eliminate $x_D$ and write $x_i=y_i+pt_i$ for $i<D$. The linear
coefficient of $pt_i$ in the phase modulo $p^2$ is $1-x_D/y_i$.
Summing the $t_i$ forces all $y_i$ to equal $x_D$ modulo $p$. Their
common residue has $D$th power $z$. There are at most $D$ such residues
and each has normalized contribution of modulus one. The
multiplicative Fourier transform is $p^{-(D-1)}\tau_{p^2}(\psi)^D$,
with Gauss sum zero for imprimitive $\psi$ and of absolute value $p$
for primitive $\psi$. There are $(p-1)^2$ primitive characters.
Parseval gives mean square $(p-1)^2p^2/\ph(p^2)^2=1$.
The units whose reductions are $D$th powers have relative size $1/D$
because the residue unit group is cyclic. This set contains the support,
which therefore has relative size at most $1/D$. Cauchy--Schwarz gives
the last bound.
\end{proof}

Let $B=\prod_{j=1}^k p_j^2$ for distinct good primes $p_j\equiv1\bmod D$
and average over primes $R\le r\le2R$, where $R=Q/B$. Here and below
the chosen primes are coprime to $fN_\pi$. At $r$ use all nonprincipal
characters, and at each $p_j^2$ use all characters. For a character
modulo $Br$, evaluate the primitive character $\chi^\circ$ inducing it.
Its conductor is $q=rB_\chi$, where $B_\chi\mid B$. Multiply the normalized average by
$1+\chi^\circ(-1)$ before averaging to select even characters. For
$k\ge1$ the mean of $\chi^\circ(-1)$ over the full prime-square part
is zero, so the resulting positive average $\EE$ has mass one.
The prime-square average on the original side is
\begin{equation}\label{eq:projection}
 H_{p^2}(n)=\mathbf 1_{n\equiv1\bmod p^2}
               +\frac{\mathbf 1_{p\mid n}}{\ph(p^2)} .
\end{equation}
On units this is orthogonality. On nonunits only the conductor-one
character contributes. At $r$ the nonprincipal projector has absolute
value at most $2\cdot\mathbf 1_{n\equiv1\bmod r}+2/r$. The even average uses
these projectors for $n$ and $-n$.

\subsection{The first moment}
Let $W$ be smooth, equal to one on $(0,1]$ and zero on $[2,\infty)$.
Its Mellin transform $\widehat W$ has a simple pole of residue one at
zero and decays rapidly on fixed vertical strips away from the pole.
Writing $\eps_\chi$ for \eqref{eq:root}, Mellin inversion and a shift
from a line to the right of $1$ to $\Rea s=-2$ give
\begin{equation}\label{eq:smoothed}
\begin{split}
 S_\chi(X)&=\sum_n a(n)\chi^\circ(n)n^{-b}W(n/X)\\
 &=F_{\chi^\circ}(b)+\eps_{\chi^\circ}\sqrt C\,q^{D/2}X^{-b}
       \sum_{m\ge1}\frac{\overline{a(m)\chi^\circ(m)}}{m}
                                  V_b\left(\frac{mX}{Cq^D}\right),\\
 V_b(y)&=\frac{1}{2\pi i}\int_{(-2)}
       \widehat W(s-b)\frac{G^\vee(1-s)}{G(s)}y^s\,ds .
\end{split}
\end{equation}
Here $G^\vee$ is the gamma factor of the dual and $b$ in this formula
is a real evaluation point near $1-2/(D+1)$. The contour shift uses
the finite part $F_{\chi^\circ}$, so the identity also holds at a
forced zero. The numerator gamma factors have their leftmost possible
pole at $\Rea s\ge1/8$ in this integral and the pole of the weight
lies at $s=b$. Moving to $1/16$ for $y\le1$ or to $-J$ for $y\ge1$
and using Stirling gives
\begin{equation}\label{eq:V}
            |V_b(y)|\ll_J\mathcal H^{A_J}\min(y^{1/16},y^{-J}).
\end{equation}
The gamma ratio depends only on $\theta\in(0,7/64]$, and $b$ lies in a
compact range, so the implied constant depends only on $J$; the factor
$\mathcal H^{A_J}$ is not needed and is harmless.

Put $x_0=(D+1)/2$ and take $X=Q^{x_0+o(1)}$ and
$B\le Q^\delta$ with $\delta$ sufficiently small. For $1<n\le2X$ the
number of primes $r\asymp R$ dividing $n-1$ or $n+1$ is bounded since
$X$ is a bounded power of $R$. The prime number theorem gives a
factor $O(\log Q/R)$ after averaging the $r$ projector.
Here the ordinary dyadic estimate follows by summing
\cite[Theorem 1.3]{PNT} over the two reduced classes modulo $3$.
For each
subset $U$ of primes of $B$, \eqref{eq:projection} specifies $p\mid n$
for $p\in U$, one reduced class modulo $M_U=B/\prod_{p\in U}p^2$,
and weight $\prod_{p\in U}\ph(p^2)^{-1}$. On a dyadic block of
scale $x\ge Q^{1/2}$, summing the main terms of
\eqref{eq:classes} gives at most
\[
  \frac{\mathcal H^A x\log^A Q}{\ph(B)}
        \prod_{p\mid B}(1+Ap^{-1/8})
       =\frac{\mathcal H^A x\log^A Q}{B}\exp(o(k)).
\]
The error after summing subsets is absorbed, since its ratio to
$x/B$ is at most $2^kB^{A+1}x^{-1/4}$ and $2^k=Q^{o(1)}$
for the primes chosen below. Below $Q^{1/2}$ the congruence part
at $r$ is empty for $n>1$. The total majorant bound then gives
$O(\mathcal H^A\log^A Q\,Q^{(1-b)/2}/R)$, smaller than the final
error when $\delta$ is small. The term $n=1$ has average exactly one.
Partial summation yields
\begin{equation}\label{eq:direct}
 \EE S_\chi(X)=1+
 O\left(\mathcal H^A\log^A Q\,
                  \frac{X^{1-b}}{Q}\exp(o(k))\right).
\end{equation}

For the dual term of \eqref{eq:smoothed}, group by the actual local
conductors $p^2,p,1$, keeping $r$ and the parity sign fixed. Each
group has fixed $q$ and weight $V_b$. Expanding the Gauss sums and
using character orthogonality gives a factor $O_D(r^{-1/2})$ at $r$,
including the removed principal character. At $p^2$ the full
contribution in the all-character normalization is
\[
 \frac1{\ph(p^2)}
   \sum_{\psi\bmod p^2}^{\mathrm{prim}}
    \left(\frac{\tau_{p^2}(\psi)}p\right)^D\overline{\psi(z)}
                    =p^{-1}K_D(z;p^2).
\]
At actual conductor $p$ the same computation gives
$p^{-3/2}K_D(z;p)+O_D(p^{-2-D/2})$ for a unit $z$.
The conductor-one contribution is at most one. The arguments are
unit multiples of $m$ or of $m^{-1}$ at the primes involved, with
zero contribution on nonunits where the character ramifies.
These changes preserve the means on units. Including $q^{D/2}$,
the full $p$ contribution is $p^{D-1}K_D$, while the conductor-$p$
part costs $O_D(p^{-(D+1)/2})$ relative to $p^{D-1}$, and conductor
one costs at most $p^{-(D-1)}$.

Let $B_2$ be the product of the prime squares at full conductor
in one group. For a dyadic block $m\asymp M\ge Q$, sum
\eqref{eq:classes} over the reduced classes modulo $B_2$ with the
weight $\prod_{p\mid B_2}|K_D(z_p(m);p^2)|$. The Chinese remainder
theorem and Lemma~\ref{lem:local} give
\[
 \frac1M\sum_{m\asymp M}b(m)\prod_{p\mid B_2}|K_D(z_p(m);p^2)|
 \ll \mathcal H^A\log^A(2M)D^{-\omega(B_2)/2}
                       +O(\mathcal H^A Q^{-c_1}).
\]
Here the error is bounded using $B_2\le Q^\delta$, $M^{-1/4}$,
and $D^k=Q^{o(1)}$. In both degrees $Cq^D/X\ge Q^6$ for
small $\delta$. Thus for $m<Q$ the small-argument bound in
\eqref{eq:V} gives a factor $Q^{-5/16}$ and one can use the total
majorant there with the pointwise local bounds. The remaining dyadic
blocks sum by \eqref{eq:V}. Since $C$ is polynomial in $\mathcal H$,
the logarithms of the resulting lengths cost only a power of
$\log Q$ once $Q\ge\mathcal H$. Summing the main bounds over conductor
patterns contributes the product
\[
 \prod_{p\mid B}\left(D^{-1/2}+O_D(p^{-(D+1)/2})
                                 +O_D(p^{-(D-1)})\right)
                     = D^{-k/2}\exp(o(k)).
\]
The $3^k$ power-saving errors are absorbed in a power saving of
$Q$. We have proved
\begin{equation}\label{eq:dual}
 |\EE(S_\chi(X)-F_{\chi^\circ}(b))|
 \ll \mathcal H^A\log^A Q\,Q^{(D-1)/2}X^{-b}
       \left(\exp\left(-\tfrac12 k\log D+o(k)\right)+Q^{-c_0}\right)
\end{equation}
for some absolute $c_0>0$. All the $o(k)$ losses here are bounded
by explicit sums of negative powers of the selected primes.

\subsection{The choice of parameters}
\label{subsec:choice}
Set $b_0=1-1/x_0$, $h_0=(\log D)/2$, and
$X=Q^{x_0}e^{-h_0k}$. If
\begin{equation}\label{eq:interval}
           b_0-\frac{h_0k}{2x_0^2\log Q}\le b\le b_0,
\end{equation}
the exponents of $X^{1-b}/Q$ and of
$Q^{(D-1)/2}X^{-b}e^{-h_0k}$ are both at most $-h_0k/(2x_0)$.
Indeed in the first exponent the change from $b_0$ contributes at
most $h_0k/(2x_0)$ and $-(1-b)h_0k\le-h_0k/x_0$. The second has
the same change bound and $(b-1)h_0k\le-h_0k/x_0$.
For $D\in\{15,25\}$, the difference of the counts at $2\log Q$ and $\log Q$ in the class $1\bmod D$ \cite[Theorem~1.3, (1.13), p.~431]{PNT} allows us to choose
\[
        k=\left\lfloor\kappa\frac{\log Q}{\log\log Q}\right\rfloor
\]
primes in $[\log Q,2\log Q]$, avoiding $fN_\pi$, for fixed sufficiently
small $\kappa>0$, with $B\le Q^\delta$. For fixed $\pi$, equations
\eqref{eq:direct} and \eqref{eq:dual} give
$\EE F_{\chi^\circ}(b)=1+o_\pi(1)$ uniformly on \eqref{eq:interval},
in degrees $15$ and $25$.

For a uniform estimate in the level put
$Q=\exp(C_1\log^2(2\mathcal H))$. There are
$O(\log(2\mathcal H)/\log\log Q)$ excluded primes in the chosen
interval, by the conductor bounds. The ratio
$k/\log(2\mathcal H)$ is bounded below, up to a positive absolute
factor, by
\[
 \frac{C_1\log(2\mathcal H)}
                      {\log C_1+2\log\log(2\mathcal H)} .
\]
Increasing the absolute effective $C_1$ makes this uniformly large.
The decaying exponential in $k$ then dominates the factors
$\mathcal H^A\log^A Q$ and the errors sum to less than $1/2$. The
prime counts at these fixed moduli are effective. All the contour
bounds use upper bounds and fixed-dimension conductor estimates.

Now take $D=15$ and $b=8\theta$. If $b$ were in \eqref{eq:interval},
\eqref{eq:forcedzero} would contradict the nonzero mean. Since
$b\le7/8$ by \cite[Theorem~1]{BB}, it follows that
$8\theta\le7/8-(\log15)k/(256\log Q)$. The comparison
$\log\log Q\ll\log\log(e^eN_\pi)$ gives Theorem~\ref{thm:real} after
decreasing $c$ to at most $7/64$, which also covers the tempered
case and $N_\pi=1$.

\section{The finite-place summation formula}
\label{sec:summation}

\subsection{Base change and coefficient bounds}
In the monomial case \cite[\S2.1, p.~179]{KimShahidi} the local parameters are induced from a unitary character or split as a sum of unitary characters. In the nonmonomial tetrahedral and octahedral cases, the Weil parameters have finite projective image \cite[Proposition~3.3.8 and its proof, p.~186]{KimShahidi}. With unitary determinant these have bounded image. Thus in all three exceptional cases the input is tempered and $\lvert\lambda_\pi(n)\rvert\le d_2(n)$, giving both finite-place conclusions. Otherwise $\Pi$ is cuspidal by \cite[Theorem~3.3.7 and Proposition~3.3.8, pp.~185--186]{KimShahidi}, since a character twist preserves cuspidality.
At each quadratic step the lift remains cuspidal
by \cite[Ch.~III, Theorems~4.2(a) and~5.1]{AC}, since a nontrivial
quadratic twist changes the central character in degree five.
At a split place the local representation is unchanged. At an
unramified input place the inducing characters are composed with the
local norm, so the Satake parameters are raised to the residue degree
even if the extension ramifies
\cite[Ch.~I, \S\S6.1--6.2 and~6.4, pp.~51--53, 59--60]{AC}.
At the real-to-complex step one restricts the archimedean parameter
to $W_{\mathbb C}$, by \cite[Theorem~8.4 and Proposition~8.7]{ClozelReal}
and the generic identification in \cite[Ch.~III, pp.~212--213]{AC}.

The fields $F$ below are totally imaginary. Write
\[
   d=15,\qquad A_0=7/8,\qquad u=9/10,\qquad
   D=[F:\Q],\qquad J_F=1+\frac{\log|\Delta_F|}{D}.
\]
From here on $D$ denotes this degree, not the degree $15$ or $25$ of
Section~\ref{sec:real}.
Fix a rational bad set $S$ containing the ramified places of the input
and an auxiliary prime greater than $5$. These primes split completely
in $F$. A tempered target at $p$ already satisfies the strict endpoint
bound. For a complementary target at $p$, a unitary Dirichlet twist
can first make the component unramified. Indeed the restriction of
the common character of the complementary pair to $\mathbb Z_p^\times$
extends, after inversion, to a Dirichlet character of prime-power
modulus, leaving the local exponent $\theta_p(\pi)$ unchanged.
After such a twist choose $S$ and the auxiliary prime away from the
target. In the tower construction the requirement that a target
prime split will be kept separate from $S$. In particular $p=2$ is
permitted as a target.

Define $c_F(\fb)$ by the good-prime product
$L^S_f(s,\Pi_F,\Sym^2)$. Ideals with prime factors above $S$ have
coefficient zero. At an unramified complementary prime $p\notin S$
and $v\mid p$ the five parameters are
$(Nv)^{4\theta_p},(Nv)^{2\theta_p},1,(Nv)^{-2\theta_p},
(Nv)^{-4\theta_p}$, where $Nv=p^{f_v}$ and $f_v$ is the residue degree.
The real powers in the symmetric square are positive, with largest
one $(Nv)^{8\theta_p}$. Hence, for $j\ge0$,
\begin{equation}\label{eq:positive}
 c_F(\fp_v^j)\ge(Nv)^{8\theta_p j},\qquad
 |c_F(\fb)|\le \tau_{15,F}(\fb)(N\fb)^{A_0}.
\end{equation}
The second bound follows from \cite[Theorem~1]{BB} for the original
$\GL_2$ representation and the residue-degree rule above. It also applies to dual coefficients, denoted
$c_F^\vee(\fb)$.

We will use the uniform bounds
\begin{equation}\label{eq:absmoment}
 \sum_{\fb}|c_F(\fb)|(N\fb)^{-1-\delta}
     \le e^{C_\pi DJ_F}\delta^{-16}\quad(0<\delta\le1/2),
 \qquad
 |c_F(\fb)|\le e^{CD}(N\fb)^u ,
\end{equation}
and the same bounds for $c_F^\vee$. For the first, let $B_v$ be a good
Satake matrix for $\Pi_F$. At tempered places
$|\operatorname{tr}\Sym^2(B_v^j)|\le15$. At complementary places
the positive parameters imply
$0\le\operatorname{tr}\Sym^2(B_v^j)\le
|\operatorname{tr}(B_v^j)|^2$. Majorizing the coefficients of the
logarithms before exponentiating shows that the absolute coefficient
series is bounded at $\sigma=1+\delta$ by
$\zeta_F(\sigma)^{15}L_f^S(\sigma,\Pi_F\times\wt\Pi_F)$.

\begin{lemma}\label{lem:logder}
Let $\pi$ and $S$ be as in Section~\ref{sec:summation}, with $\Pi$ cuspidal, and let $F$ be a totally imaginary field of degree $D$, reached from $\Q$ by
successive quadratic extensions, in which every prime of $S$ splits
completely. Then for $1<\sigma\le2$,
\[
 -\Rea\frac{L_f'}{L_f}(\sigma,\Pi_F\times\wt\Pi_F)\le\frac1{\sigma-1}+C_\pi DJ_F,
 \qquad
 -\frac{\zeta_F'}{\zeta_F}(\sigma)\le\frac1{\sigma-1}+CDJ_F,
\]
and
$L_f^S(\sigma,\Pi_F\times\wt\Pi_F)\le e^{C_\pi DJ_F}(\sigma-1)^{-1}$ and
$\zeta_F(\sigma)\le e^{CDJ_F}(\sigma-1)^{-1}$.
\end{lemma}

\begin{proof}
Write $L_f(s)=L_f(s,\Pi_F\times\wt\Pi_F)$, let $L_\infty(s)$ be its
archimedean factor and put $N_F=|\Delta_F|^{25}N\mathfrak f$, where
$\mathfrak f$ is the conductor of the pair. The completed function
$\Lambda(s)=s(s-1)N_F^{s/2}L_\infty(s)L_f(s)$ is entire of order one and
satisfies $\Lambda(s)=W\Lambda(1-s)$ with $|W|=1$, since the pair is its
own contragredient \cite[(3.8)]{HT}. The completed self-convolution has
simple poles at one and zero \cite[II.2 and Appendix, p.~667]{MW},
which the factor $s(s-1)$ removes. For absolute convergence to the
right of one see \cite[\S1 and proof of Theorem~3, pp.~6, 11]{Brumley}.
Thus $\Lambda$ has no zeros in $\Rea s>1$, and by the functional
equation none in $\Rea s<0$. Since $\Lambda(0)=W\Lambda(1)\ne0$, the Hadamard product
\cite[(3.11)]{HT} gives
\[
 \frac{\Lambda'}{\Lambda}(s)=b_\Lambda+\sum_\rho\Bigl(\frac1{s-\rho}+\frac1\rho\Bigr),
\]
over the zeros $\rho$ with multiplicity. The functional equation gives
$\Lambda'/\Lambda(s)=-\Lambda'/\Lambda(1-s)$, and $\rho\mapsto1-\rho$
permutes the zeros and preserves $|\Im\rho|$. Summing over
$|\Im\rho|\le T$ and letting $T\to\infty$, the terms $1/(s-\rho)$ cancel
against those from $1-s$, so $2b_\Lambda=-\lim_T\sum_{|\Im\rho|\le T}2/\rho$.
As $0\le\Rea\rho\le1$ and $\sum_\rho|\rho|^{-2}<\infty$, the series
$\sum_\rho\Rea(1/\rho)$ converges absolutely, and
$\Rea b_\Lambda=-\sum_\rho\Rea(1/\rho)$. Hence for real $\sigma>1$
\[
 \Rea\frac{\Lambda'}{\Lambda}(\sigma)=\sum_\rho\frac{\sigma-\Rea\rho}{|\sigma-\rho|^2}\ge0 .
\]
Taking logarithmic derivatives in the definition of $\Lambda$,
\[
 -\Rea\frac{L_f'}{L_f}(\sigma)\le\frac1{\sigma-1}+\frac1\sigma
   +\frac12\log N_F+\Bigl|\frac{L_\infty'}{L_\infty}(\sigma)\Bigr| .
\]
Here $\log N_F=O_\pi(DJ_F)$. The discriminant contributes
$25\log|\Delta_F|$. Outside $S$ the base change is unramified, and at
the $D$ places over each $p\in S$ we have $F_v=\Q_p$ and
$\Pi_{F,v}=\Pi_p$, so $\log N\mathfrak f=D\sum_{p\in S}a(\Pi_p\times\wt\Pi_p)\log p$.
The archimedean factor is a product, over the $D/2$ complex places,
of the same $25$ factors $\Gamma_{\mathbb C}(s+\mu_k)$, with fixed $\mu_k$
of real part at least $-8\theta_\infty(\pi)\ge-7/8$. On $1<\sigma\le2$
each $\Gamma_{\mathbb C}'/\Gamma_{\mathbb C}(\sigma+\mu_k)$ is bounded in terms of
the $\mu_k$, so $|L_\infty'/L_\infty(\sigma)|=O_\pi(D)$. This proves the
first inequality. The local factors removed at the $D|S|$ places over
$S$ are fixed, and on $1\le\sigma\le2$ their logarithmic derivatives are
bounded in terms of $\pi$, so the same inequality holds for $L_f^S$
with a larger $C_\pi$.

For real $\sigma>1$ the logarithm of $L_f^S(\sigma)$ is a series with
nonnegative coefficients, so $L_f^S(\sigma)>0$. At a good place $v$
the twenty-five parameters of the pair have absolute value at most
$(Nv)^{7/8}$. Since there are at most $D$ places over each prime $p$
and $Nv\ge p$, this gives
$\log L_f^S(2)\le25D\log\zeta(9/8)$. Integrating the inequality for
$L_f^S$ from $\sigma$ to $2$ gives
$\log L_f^S(\sigma)\le\log L_f^S(2)+\log\bigl(1/(\sigma-1)\bigr)+C_\pi DJ_F$.

For $\zeta_F$ the same argument applies to
$s(s-1)|\Delta_F|^{s/2}\Gamma_{\mathbb C}(s)^{D/2}\zeta_F(s)$, which is entire of
order one and satisfies a functional equation of the same shape
\cite[\S3.1]{HT}, with the bound
$|\Gamma_{\mathbb C}'/\Gamma_{\mathbb C}(\sigma)|=O(1)$ on $1<\sigma\le2$ and with
$\log\zeta_F(2)\le D\log\zeta(2)$.
\end{proof}

By Lemma~\ref{lem:logder} with $\sigma=1+\delta$, the bound
$\zeta_F(\sigma)^{15}L_f^S(\sigma,\Pi_F\times\wt\Pi_F)$ for the absolute
coefficient series is at most $e^{C_\pi DJ_F}\delta^{-16}$. This proves
the first bound in \eqref{eq:absmoment}, with an exponent $16$ that does
not depend on $D$. For the pointwise
bound absorb $\tau_{15,F}$ in $(N\fb)^{1/40}$. At large norms this
costs nothing since $\binom{j+14}{14}\le15^j$. At smaller norms a
bounded local constant suffices at each prime, and there are at most
$D$ primes over any fixed rational prime. This gives the second
bound since $u-A_0=1/40$.

\subsection{Local transforms and pole control}
Use multiplicative Haar measures giving volume one to the finite unit
groups, and the additive character obtained using the trace to $\Q$.
For residue degrees, absolute ideal norms and local degrees see \cite[Theorems~5.31 and~6.9, \S6.4 and Theorem~11.20(3)--(4)]{Sutherland}. For the trace dual, compatibility with completion, the norm of the different, the ramification criterion and the discriminant in towers see \cite[Definition~12.2, Proposition~12.4, Theorems~12.16 and~12.19 and Proposition~12.27]{Sutherland}.
At an ordinary good place take
$g_v(\varpi_v^j z)=c_F(\fp_v^j)$ for $j\ge0$ and zero otherwise,
where $z$ is a unit. At each place over $S$ take
$g_v(z)=\mathbf1_{\OO_v^\times}(z)\overline{\eta_v(z)}$
with a prescribed sufficiently ramified square character $\eta_v$
on units. At the auxiliary prime choose the depth so that
$\eta_v^5$ is ramified. At the other chosen bad places take the depth
above the needed local ramification breaks. This makes the local
twisted $L$-factors one. Choose a further degree-one prime $\fq$
of residue norm $q>15$, away from $S$ and the different, and put
\begin{equation}\label{eq:qtest}
 g_\fq(z)=\tfrac12(\mathbf1_{z\equiv1\bmod\fq}
                       +\mathbf1_{z\equiv-1\bmod\fq})
                  -\frac{\mathbf1_{\OO_\fq^\times}(z)}{q-1},
\end{equation}
supported on the units. Its Mellin coefficient is $1/(q-1)$
on nontrivial even residue characters and zero on all other unit
characters. At a complex place put $g_v(z)=\phi(|z|_v)$, with
$|z|_v=|z|^2$, where $\phi$ is a fixed smooth nonnegative function
compactly supported on $\mathbb R_{>0}$ and $\phi(1)=1$.

Every selected unitary idele class character $\chi$ (unramified at ordinary places, equal to $\eta_v$ on units over $S$, trivial on $1+\fq$ and even and nontrivial modulo $\fq$, trivial on the unit circle at complex places; see the proof of \eqref{eq:sum}) is trivial on
the local signs. It is a square globally. In fact, if $x^2=a\in
F^\times$ for an idele $x$, then $a$ is a square in every completion,
hence in $F$. Dividing by a global square root of $a$ represents the
class of $x$ by its local signs. Thus $\chi$ is trivial on the
kernel of squaring. On the compact norm-one class group it descends
to a continuous character of the closed image of squaring, which
extends to that group by character extension. On the positive norm
factor the real frequency can be halved. This gives $\chi=\psi^2$.

For a selected character the square factors are those of
$L(s,\Pi_F\otimes\psi,\Sym^2)$. Blomer--Brumley
\cite[\S3, (3.4)--(3.5)]{BB} give the holomorphy of the partial
symmetric-square function for a non-self-dual cuspidal input,
with the ramified places of that input and the infinite places
omitted. They also give the partial functional equation and moderate
growth with those omissions \cite[\S3, p.~591]{BB}. For our summation
the omitted places are
the archimedean places, the places over $S$, and $\fq$.
The omitted finite factors equal one for the selected
character. At the auxiliary place the square of the central character
of $\Pi_F\otimes\psi$ restricts to $\eta_v^5$ on units. Its
ramification excludes self-duality even up to a norm twist.
At a finite place $v$, write $\rho_v$ for the parameter of $\Pi_{F,v}$. Since $\chi_v=\psi_v^2$, we have $\Sym^2(\rho_v\otimes\psi_v)=(\Sym^2\rho_v)\otimes\chi_v$. With the same nontrivial additive character on both sides, \cite[Theorem~1.1, p.~3]{CST} applied to $\Pi_{F,v}\otimes\psi_v$ and \cite[Theorem~1.1, p.~2, and \S2]{She} applied to the $\chi_v$-twisted square of $\Pi_{F,v}$ identify the local $L$- and $\eps$-factors even when only $\psi_v$ ramifies.
Write $T=S_\infty\cup S_F\cup\{\fq\}$, where $S_F$ consists of the
places above $S$, and $H(s)=L^T(s,\Pi_F,\Sym^2\otimes\chi)$.
For a fixed norm-one Fourier mode take $\chi$ and its root trivial
on the diagonal positive norm factor. A further unitary norm twist
only translates the variable. The function $H$ is meromorphic by
restoring finitely many Euler factors to the partial product above.
Use normalized Siegel induction on split $\GSpin_{11}$ from
$(\Pi_F|\det|^{s/2})\boxtimes\chi^{-1}$ and the unnormalized
standard intertwiner. The reflected first component at parameter
zero is $\wt\Pi_F\otimes\chi^{-1}$, with central character
$\eta_v^{-5}\ne1$ on auxiliary units. Thus the global operator on
$K$-finite sections is holomorphic for $\Rea s>0$
\cite[Corollary 2.2]{Kim99}. The single adjoint representation is
$\Sym^2\otimes z^{-1}$ \cite[Proposition 5.6(a)]{Asgari}.
At every $v\notin T$ the inducing datum is spherical even if
$\psi_v$ ramifies. Its scalar is $H_v(s)/H_v(1+s)$
\cite[\S19.3]{HS}, with induction exponent $s/2$.

Normalize the omitted finite open-cell evaluations to one as in
Section~\ref{sec:real}. In the compact picture the paired global
evaluation on $K_\infty$-finite sections is, up to a fixed nonzero
measure constant,
\[
 \frac{H(s)}{H(1+s)}
 \prod_{v\mid\infty}\ell_v\big((A_v(s)f_v)(1)\big),
\]
first by convergence and then meromorphically. Here $A_v$ denotes
the local standard integral and $\ell_v$ a continuous functional.
For the irreducible unitary inducing data, the polynomial regularization and seminorm estimates in \cite[\S1, pp.~3--4 and~8--9, Corollary~1.4, (1.13), and Theorem~1.5]{vBS} give continuous Laurent coefficients on smooth sections by Cauchy integration in the compact picture. At each point of $\Rea s>0$ the negative Laurent coefficients of the displayed product vanish on $K_\infty$-finite sections, hence by density on smooth sections. This also allows holomorphic families of sections.
On the open cell at each infinite place take a compactly supported
smooth function of integral one times a smooth vector paired to one
by $\ell_v$, extending by induction and zero off the cell.
Its paired integral is identically one by continuation. Thus the
ratio is holomorphic. By \eqref{eq:absmoment} the sum over retained
prime powers converges absolutely at $1+s$, and each Euler factor
there is regular and nonzero by the local bound. Hence $H(1+s)$
is regular and nonzero, and $H(s)$ is holomorphic for $\Rea s>0$.
The same proof applies to the dual.
For $\Rea s\le0$ the partial functional
equation expresses the function by the dual partial function on
$\Rea(1-s)\ge1$ and the omitted local factors. At the omitted
finite places the latter are epsilon monomials. At the retained
primes in the different the trace character also contributes epsilon
monomials to the reflection. At infinity the ratio
$L_v^\vee(1-s)/L_v(s)$ is regular there since the numerator
has its rightmost pole at most $7/8$ in its own argument.
When $2\notin S$ no place above $2$ lies in $T$, so the dyadic Euler
factors remain in $H$; this is needed when $p=2$ is the target.
Fix one mode. Enlarge $T$ to a finite $T'$ containing also the
ramification of $\psi$ and the primes in the different. With $P$
the product of the reciprocal local factors at $T'\setminus T$ we
have $L^{T'}(s,\Pi_F,\Sym^2\otimes\chi)=P(s)H(s)$.
Apply \cite[\S2.1, Definition~2.4(1) and Theorem~5.1(2)]{FL} to $\Pi_F\boxtimes\chi$ normalized on the split centers. For the prescribed partial product, multiplication by a nonzero polynomial in $s$ gives an entire function of finite order. The set $T'$ contains all prescribed omissions, including the primes ramified in $F/\Q$. Each further omission multiplies the product by an entire exponential polynomial, so the same conclusion holds for $P(s)H(s)$.
On any enlarged closed vertical strip the zeros of $P$ lie in a
finite union of vertical arithmetic progressions. Around each
point of the original strip one can choose a circle of radius
between $1/2$ and $1$ a fixed positive distance from those zeros,
since their number in each disk of radius two is bounded.
Each factor is periodic in the imaginary direction, so $|P|$ is
bounded below on these circles. The maximum modulus principle for
the now entire $H$ gives finite-order growth in the strip, treating
bounded heights separately. Absolute convergence on the right and
the functional equation with Stirling's estimate on the left give
polynomial outer bounds. Phragm\'en--Lindel\"of gives polynomial
growth throughout. The compact Mellin transforms at infinity then
give rapid decay for the shift. The constants here may depend on
the field and the mode.

Define $G_\fq(x)=\sum_{\gamma\in F^\times}g(\gamma x)$ with
$g=\prod_v g_v$. We use the completed functional equation
\cite[Theorem~7.7, (7.7)--(7.9)]{Shahidi}, retaining the local
$\eps$-factors at places in the different. Compare
\cite[\S3, (3.4)--(3.5), and Proposition~2]{BB} for the partial
equation and a related summation with squared argument and possible
residues. With the above pole exclusion, the test quotients and
Mellin inversion detailed below give
\begin{equation}\label{eq:sum}
            G_\fq(x)=|x|_{\A_F}^{-1}
                         \sum_{\gamma\in F^\times}g^*(\gamma/x).
\end{equation}
Let $a_v$ be the actual conductor exponent of the twisted symmetric
square at $v\mid S$. Define
\[
   \fc=\mathfrak d_F^{15}\prod_{v\mid S}\fp_v^{a_v}.
\]
This ideal excludes the twisting-prime factor $\fq^{15}$. We have
$N\fc\le e^{C_\pi DJ_F}$. Put $n_v=\ord_v\fc$. The dual product
$g^*=\prod_vg_v^*$ is as follows.

\emph{Ordinary good places.} The dual at valuation $j$ is
$(Nv)^{-n_v/2}c_F^\vee(\fp_v^{j+n_v})$, with zero for a negative
coefficient index. Here $n_v=15\ord_v\mathfrak d_F$, which is zero
outside the different.

\emph{Prescribed bad places.} The dual is supported on $j=-n_v$, where
it equals $(Nv)^{-n_v/2}$ times a unit character and a fixed phase:
$g_v^*(\varpi_v^{-n_v}z)=(Nv)^{-n_v/2}w_v\eta_v(z)$ for units $z$. Here
$\eta_v^\circ$ is the character equal to $\eta_v$ on units and to one at
$\varpi_v$, and $w_v=\eps(1/2,\Sym^2\Pi_{F,v}\otimes\eta_v^\circ,\psi_v)$
is a local root number. It has absolute value one, since the parameter
of $\Sym^2\Pi_{F,v}\otimes\eta_v^\circ$ has its dual as complex conjugate,
$\Pi_{F,v}$ being unitary.

\emph{The twisting prime.} At $\fq$ the dual is supported on valuation
$-15$, where $g_\fq^*(\varpi_\fq^{-15}z)=q^{-8}\mathcal K_q(z)$ for units
$z$, read modulo $\fq$. Here, using the induced additive character on
the residue field and the normalization of Section~\ref{sec:real},
\[
 \mathcal K_q(z)=\tfrac12(K_{15}(z;q)+K_{15}(-z;q))
                         +\frac1{(q-1)q^7}
                       \qquad(z\in\F_q^\times).
\]
With the conventions for $Z_v$ and the local $\eps$-factors fixed below, before Lemma~\ref{lem:localsum}, this formula is exact.

\emph{Complex places.} The dual is radial,
$g_v^*(z)=W_v(|z|_v)$, with Mellin transform
\begin{equation}\label{eq:dualarch}
        \widehat W_v(s)=\eps_v\,L_v^\vee(s)
                                  \frac{\widehat\phi(1-s)}{L_v(1-s)} ,
\end{equation}
where $L_v$ and $L_v^\vee$ are the archimedean factors of
$\Sym^2\Pi_{F,v}$ and $\Sym^2\wt\Pi_{F,v}$, and $\eps_v$ is the
archimedean $\eps$-factor, a constant. The poles of $L_v^\vee$ have real
part at most $7/8$, $1/L_v$ is entire, and $\widehat\phi$ decays rapidly
in vertical strips, so by Stirling's formula $\widehat W_v$ is
holomorphic and rapidly decreasing on $\Rea s>7/8$. Thus $W_v$ is
given by Mellin inversion on any line $\Rea s=c>7/8$.

For a place $v$, a unitary character $\chi_v$ of $F_v^\times$ and a
function $f$ on $F_v^\times$ put
\[
 Z_v(f,\chi_v,s)=\int_{F_v^\times}f(x)\chi_v(x)|x|_v^s\,d^\times x .
\]
At a complex place the measure is normalized by
$\int f(|z|_v)\,d^\times z=\int_0^\infty f(r)\,dr/r$, so that
$Z_v(\phi(|\cdot|_v),|\cdot|_v^{i\tau},s)=\widehat\phi(s+i\tau)$. Let
$L_v(s,\chi_v)$ and $L_v^\vee(s,\chi_v)$ be the local factors of
$\Sym^2\Pi_{F,v}\otimes\chi_v$ and of $\Sym^2\wt\Pi_{F,v}\otimes\chi_v^{-1}$,
let $\eps_v(s,\chi_v)$ be the $\eps$-factor of the former with respect
to the trace character, and put
\[
 \gamma_v(s,\chi_v)=\eps_v(s,\chi_v)\frac{L_v^\vee(1-s,\chi_v)}{L_v(s,\chi_v)} .
\]
These are the local factors of the completed functional equation
\cite[Theorem~7.7]{Shahidi}. At finite places they are identified with
those of the parameters as above \cite[Theorem~1.1]{She}.

\begin{lemma}\label{lem:localsum}
At every place $v$ and for every unitary character $\chi_v$,
\begin{equation}\label{eq:localsum}
 Z_v(g_v^*,\chi_v^{-1},1-s)=\gamma_v(s,\chi_v)\,Z_v(g_v,\chi_v,s).
\end{equation}
Both sides vanish unless, according to the type of $v$, $\chi_v$ is
unramified (ordinary places), equals $\eta_v$ on the units (places over
$S$), is trivial on $1+\fq$ and induces a nontrivial even character of
$(\OO_\fq/\fq)^\times$ (at $\fq$), or is trivial on the unit circle
(complex places). At an ordinary place with $\chi_v$ unramified,
$Z_v(g_v,\chi_v,s)=L_v(s,\chi_v)$ and
$\eps_v(s,\chi_v)=\chi_v(\varpi_v)^{n_v}(Nv)^{n_v(1/2-s)}$.
\end{lemma}

\begin{proof}
\emph{Ordinary places.} Both test functions are invariant under the
units, so both sides vanish unless $\chi_v$ is unramified. Then, as the
units have volume one and an unramified twist multiplies the $j$th
coefficient by $\chi_v(\varpi_v)^j$,
\[
 Z_v(g_v,\chi_v,s)=\sum_{j\ge0}c_F(\fp_v^j)\chi_v(\varpi_v)^j(Nv)^{-js}
   =L_v(s,\chi_v).
\]
Similarly, substituting $k=j+n_v$,
\[
\begin{split}
 Z_v(g_v^*,\chi_v^{-1},1-s)&=(Nv)^{-n_v/2}\sum_{j\ge-n_v}
   c_F^\vee(\fp_v^{j+n_v})\chi_v(\varpi_v)^{-j}(Nv)^{-j(1-s)}\\
 &=\chi_v(\varpi_v)^{n_v}(Nv)^{n_v(1/2-s)}L_v^\vee(1-s,\chi_v).
\end{split}
\]
The trace character is trivial exactly on $\fp_v^{-e}$, where
$e=\ord_v\mathfrak d_F$, so it is obtained from a character of
conductor $\OO_v$ by the multiplier $\varpi_v^{e}$. The parameter of
$\Sym^2\Pi_{F,v}\otimes\chi_v$ is unramified of dimension $15$, with
determinant $\chi_v^{15}$ since $\Pi_{F,v}$ has trivial central
character. Hence its $\eps$-factor is
$\chi_v(\varpi_v)^{15e}(Nv)^{15e(1/2-s)}$, which is the stated value with
$n_v=15e$, and \eqref{eq:localsum} follows.

\emph{Places over $S$.} Here $F_v=\Q_p$ and the trace character is
unramified at $v$. Now $Z_v(g_v,\chi_v,s)=\int_{\OO_v^\times}\overline{\eta_v}\chi_v\,d^\times z$
is one if $\chi_v=\eta_v$ on the units and zero otherwise. Likewise
\[
 Z_v(g_v^*,\chi_v^{-1},1-s)=(Nv)^{-n_v/2}w_v\chi_v(\varpi_v)^{n_v}(Nv)^{n_v(1-s)}
   \int_{\OO_v^\times}\eta_v\overline{\chi_v}\,d^\times z .
\]
Suppose $\chi_v=\eta_v$ on the units. Both local $L$-factors are one by
the choice of depth, and $\chi_v=\eta_v^\circ\mu$ with $\mu$ unramified
and $\mu(\varpi_v)=\chi_v(\varpi_v)$. The $\eps$-factor has the form
$\eps(1/2)(Nv)^{a_v(1/2-s)}$, and the unramified twist multiplies it
by $\mu(\varpi_v)^{a_v}$. So
$\gamma_v(s,\chi_v)=w_v\chi_v(\varpi_v)^{n_v}(Nv)^{n_v(1/2-s)}$, with
$n_v=a_v$, which is \eqref{eq:localsum}. The factor $(Nv)^{-n_v/2}$ is
needed: for $\Rea s=\sigma$ the shell at $-n_v$ alone contributes
$(Nv)^{n_v(1-\sigma)}$ in absolute value, while the $\eps$-factor has
absolute value $(Nv)^{n_v(1/2-\sigma)}$.

\emph{The twisting prime.} The prime $\fq$ has degree one and lies
outside $S$ and the different, so $F_\fq=\Q_q$ with uniformizer $q$,
and the trace character is the standard one. Both test functions are
invariant under $1+\fq$, so both sides vanish unless $\chi_\fq$ is
trivial on $1+\fq$, that is, unless $\chi_\fq$ equals a character $\xi$
of $\F_q^\times$ on the units. As $1+\fq$ has volume $1/(q-1)$,
\[
 Z_\fq(g_\fq,\chi_\fq,s)=\frac1{q-1}\Bigl(\frac{1+\xi(-1)}2-[\xi=1]\Bigr),
\]
which is $1/(q-1)$ for even nontrivial $\xi$ and zero otherwise. For
such $\xi$ both local $L$-factors are one, since
$\Sym^2\Pi_{F,\fq}\otimes\chi_\fq$ is a sum of the ramified characters
$\mu_k\chi_\fq$, $1\le k\le15$, with $\mu_k$ unramified and
$\prod_k\mu_k=1$. Its $\eps$-factor is the product of theirs. By Tate's
formula, for even $\xi$,
$\eps(s,\mu_k\chi_\fq,\psi_\fq)=\mu_k(q)\chi_\fq(q)q^{1/2-s}\tau(\bar\xi)/\sqrt q$.
Therefore
\[
 \gamma_\fq(s,\chi_\fq)=\chi_\fq(q)^{15}\Bigl(\frac{\tau(\bar\xi)}{\sqrt q}\Bigr)^{15}q^{15(1/2-s)} .
\]
On the other side,
\[
 Z_\fq(g_\fq^*,\chi_\fq^{-1},1-s)=q^{-8}\chi_\fq(q)^{15}q^{15(1-s)}
   \frac1{q-1}\sum_{z\in\F_q^\times}\mathcal K_q(z)\overline{\xi(z)} .
\]
The hyper-Kloosterman sum has the multiplicative Fourier expansion
\[
 K_{15}(z;q)=\frac{q^{1/2}}{q-1}\sum_\xi
   \Bigl(\frac{\tau(\bar\xi)}{\sqrt q}\Bigr)^{15}\xi(z).
\]
Its even projection keeps the even characters, and since
$\tau(1)^{15}=-1$, deleting the trivial character adds
$1/((q-1)q^7)$. This gives
\[
 \frac1{q-1}\sum_{\substack{\xi\ne 1\\ \xi(-1)=1}}
          \left(\frac{\tau(\bar\xi)}{\sqrt q}\right)^{15}\xi(z)
                  =q^{-1/2}\mathcal K_q(z).
\]
By orthogonality the average of $\mathcal K_q\overline\xi$ is
$q^{1/2}(q-1)^{-1}(\tau(\bar\xi)/\sqrt q)^{15}$ for even nontrivial
$\xi$, and zero otherwise. Thus the shell contributes $q^{-15/2}$ and the
Fourier coefficient $q^{-1/2}$, the overall magnitude is $q^{-8}$, and
\eqref{eq:localsum} holds at $\fq$.

\emph{Complex places.} Write
$\chi_v(z)=|z|_v^{i\tau}(z/|z|)^m$. Both test functions are radial, so
both sides vanish unless $m=0$. Then
$Z_v(g_v,\chi_v,s)=\widehat\phi(s+i\tau)$ and, for $\Rea s<1/8$,
$Z_v(g_v^*,\chi_v^{-1},1-s)=\widehat W_v(1-s-i\tau)$. The local factors of
the twist are those of $\Sym^2\Pi_{F,v}$ at $s+i\tau$, and the
$\eps$-factor is the constant $\eps_v$. So \eqref{eq:localsum} is
\eqref{eq:dualarch} at $1-s-i\tau$, and it holds for all $s$ by
continuation.
\end{proof}

\begin{proof}[Proof of \eqref{eq:sum}]
Give $\A_F^\times$ the product of the local measures and $C_F$ the
quotient measure, and write $C_F=C_F^1\times\mathbb R_{>0}$, embedding $y>0$ as the idele with component $y^{1/D}$ at each complex place and $1$ at the finite places, so that $|y|_{\A_F}=y$. Put $G_\fq^*(x)=\sum_{\gamma\in F^\times}g^*(\gamma x)$.
Both sides of \eqref{eq:sum} are continuous on $C_F$. On the left, for
$x$ in a compact set only finitely many $\gamma$ contribute, since
$\phi$ has compact support and the finite support conditions bound
the norm of the ideal involved. On the right the sum converges locally
uniformly by \eqref{eq:envelope} with $r=1$. The proof of
\eqref{eq:envelope} below uses only \eqref{eq:absmoment} and the
archimedean bound of Section~\ref{subsec:archbound}, not \eqref{eq:sum}.

Let $\omega$ be a character of the compact group $C_F^1$, extended to
$C_F$ trivially on the diagonal positive factor. For $y>0$ let
$G_\omega(y)$ and $G_\omega^*(y)$ be the $\omega$-Fourier coefficients
of $t\mapsto G_\fq(ty)$ and of $t\mapsto|ty|^{-1}G_\fq^*((ty)^{-1})$ on
$C_F^1$. Unfolding the sum over $F^\times$ gives, for some constant
$\kappa>0$ depending only on the measures,
\[
 \int_0^\infty G_\omega(y)y^s\frac{dy}y=\kappa Z(g,\omega,s)\quad(\Rea s>1),
 \qquad
 \int_0^\infty G_\omega^*(y)y^s\frac{dy}y=\kappa Z(g^*,\omega^{-1},1-s)\quad(\Rea s<0),
\]
where $Z(f,\omega,s)=\prod_vZ_v(f_v,\omega_v,s)$. Both integrals
converge absolutely: at the ordinary places by \eqref{eq:absmoment} for
$c_F$ and for $c_F^\vee$, with finitely many shifted places; at the
places over $S$ and at $\fq$ trivially; and at the complex places since
$\phi$ has compact support and $W_v(r)\ll r^{-c}$ for every $c>7/8$.
Call $\omega$ selected if $\omega_v$ satisfies the local condition of
Lemma~\ref{lem:localsum} at every place. If $\omega$ is not selected,
both transforms vanish, and then $G_\omega=G_\omega^*=0$.

Let $\omega$ be selected, with $\omega_v=|\cdot|_v^{i\tau_v}$ at the
complex places. By Lemma~\ref{lem:localsum},
$Z(g,\omega,s)=(q-1)^{-1}H(s)\prod_{v\mid\infty}\widehat\phi(s+i\tau_v)$
for $\Rea s>1$. By the pole control and growth above, this is entire
and decays rapidly in vertical strips. Mellin inversion on $\Rea s=2$
and a shift to $\Rea s=-1$ give
\[
 G_\omega(y)=\frac{\kappa}{2\pi i}\int_{(-1)}Z(g,\omega,s)y^{-s}\,ds .
\]
For $\Rea s<0$, Lemma~\ref{lem:localsum} gives
\[
 Z(g^*,\omega^{-1},1-s)=\prod_{v\notin T}\eps_v(s,\omega_v)\cdot
   H^\vee(1-s)\prod_{v\in T}\gamma_v(s,\omega_v)Z_v(g_v,\omega_v,s),
\]
with $H^\vee(1-s)=L^T(1-s,\wt\Pi_F,\Sym^2\otimes\omega^{-1})$. Only the
finitely many $\eps_v$ at primes in the different differ from one. The
completed functional equation \cite[Theorem~7.7]{Shahidi}, divided by
the local factors at $T$, reads
$H(s)=\prod_{v\notin T}\eps_v(s,\omega_v)\prod_{v\in T}\gamma_v(s,\omega_v)\,H^\vee(1-s)$.
Hence $Z(g^*,\omega^{-1},1-s)=Z(g,\omega,s)$ on $\Rea s=-1$, and Mellin
inversion for $G_\omega^*$ on that line gives $G_\omega^*=G_\omega$.

For each $y>0$ the continuous functions $t\mapsto G_\fq(ty)$ and
$t\mapsto|ty|^{-1}G_\fq^*((ty)^{-1})$ on the compact abelian group
$C_F^1$ therefore have the same Fourier coefficients, so they are
equal. This is \eqref{eq:sum}. Inverting one mode at a time avoids any
bound uniform in the archimedean frequencies. This argument uses the
partial holomorphy for the compact finite-target test.
\end{proof}

\subsection{An archimedean summation bound}
\label{subsec:archbound}
On each of the lines $\Rea s=u$ and $\Rea s=3$, Stirling and the
rapid decay of $\widehat\phi$ in \eqref{eq:dualarch} give an
$L^1$ bound for the integrand independent of $F$ at each individual
place. The archimedean types are fixed. The rightmost possible
numerator pole has real part at most $7/8<u$. Inverting on the two
lines bounds the product of the dual weights by $e^{C_\pi D}E(t)$,
where
\[
                   E(t)=\prod_{v\mid\infty}\min(t_v^{-u},t_v^{-3}).
\]
The compact original test admits the same envelope with a fixed
constant per place.

For any fractional ideal $\fj_0$, positive numbers $b_v$, and
$t_v=b_v|\beta|_v$, put $Z=N\fj_0\prod_v b_v^{-1}$. If
$\fb=(\beta)\fj_0$ is integral, $\prod_v t_v=N\fb/Z$. For $Z\ge2$
and $r=1,2$,
\begin{equation}\label{eq:envelope}
  \sum_{\beta}|c_F^\vee(\fb)|^r E(t)^r
      \le e^{C_\pi DJ_F}(1+\log Z)^C Z^{1+(r-1)u}.
\end{equation}
The sum is over $\beta$ giving integral ideals in the coefficient
support, and the same estimate holds for the original coefficients.
To prove it partition by integers $k_v$ with
$e^{k_v}\le t_v<e^{k_v+1}$. Generators of one ideal in a box
differ by units with uniformly bounded conjugates. Distinct
algebraic integers have some conjugate separation at least one,
since the norm of their difference is a nonzero integer.
Packing in a product of complex disks bounds the number of
generators per box by $e^{CD}$. Apply the first bound of
\eqref{eq:absmoment} at
$\sigma=1+\min(1/2,(1+\log Z)^{-1})$ and the pointwise bound to
$r-1$ factors of the coefficients. In a box this gives a factor
$Z^{\sigma+(r-1)u}\prod_v e^{-c_0|k_v|+O(1)}$ with absolute
$c_0>0$. For negative $k_v$ the decay rate is
$\sigma-u\ge1/10$, and for positive $k_v$ it is
$3r-\sigma-(r-1)u>0$. Sum the geometric series and use
$Z^{\sigma-1}\le e$. An additional factor $1+\sum_v|k_v|$
in the sum costs only $e^{CD}$, by summing one weighted geometric
series at a time.

\section{Simultaneous large ideal coefficients}
\label{sec:targets}

\subsection{A moment for distinct dilations}
For $q$ a prime greater than $15$, let $a_1,\ldots,a_M\in\F_q^\times$
be distinct up to sign, and let $|w_i|\le1$. For every integer $k\ge1$,
\begin{equation}\label{eq:highmoment}
 \sum_{z\in\F_q^\times}
       \left|\sum_{i=1}^M w_i\mathcal K_q(a_i z)\right|^{2k}
       \le (Ck)^{2k}\big(qM^k+\sqrt q\,M^{2k}\big)
\end{equation}
with an absolute $C$. Expand the moment and use the two signs in
$\mathcal K_q$. The normalized rank-fifteen Kloosterman sheaf has geometric monodromy
$\mathrm{SL}_{15}$, and its dual is its pullback by $z\mapsto-z$
\cite[Theorem~4.1.1, Corollaries~4.1.3--4.1.4 and Theorem~11.1]{Katz}.
Distinct dilations modulo sign have product geometric monodromy
\cite[Example~2.3(1), Lemma~2.4 and \S3.3]{FKM}.
A singleton class has signed multiplicity $\pm1\bmod 15$, so the
top compactly supported cohomology vanishes
\cite[Theorem~1.5(2) and Corollary~3.4]{FKM}. The rank is $15^{2k}$,
the tensor product is tame at zero, and the maximal break at infinity
is bounded by the fixed maximal break of each factor. Indeed any
higher ramification group acting trivially on every factor also acts
trivially on the tensor product. The Euler characteristic and trace formulas
\cite[\S\S2.3.1--2.3.3]{Katz} bound the dimension of $H_c^1$ by
$O(15^{2k})$. The weight bound \cite[Corollary~3.3.4]{WeilII}
therefore gives $O(C^{2k}\sqrt q)$ for each such complete sum. At most $(2k)^{2k}M^k$
tuples have no singleton, since they involve at most $k$ classes.
For those tuples the pointwise bound costs $O(C^{2k}q)$.
Terms involving the deleted principal character contribute
$O(C^{2k}q^{-7})$ per tuple after summing over $z$. These estimates
give \eqref{eq:highmoment} with the displayed dependence on $k$.

\begin{lemma}\label{lem:targets}
Let $\pi$ and $S$ be fixed as in Section~\ref{sec:summation}, with
$\Pi$ cuspidal, and let $F$ run through totally imaginary fields
reached from $\Q$ by successive quadratic extensions, in each of which
every prime of $S$ splits completely, with $c_F$ defined from $\Pi_F$
as in Section~\ref{sec:summation}. Let $\log X=DL$ and suppose, along a
sequence of such fields, that
\begin{equation}\label{eq:scales}
 L\longrightarrow\infty,\qquad
 \tfrac1{10}\log L\le D\le10\log L,\qquad
 L/J_F^{10}\longrightarrow\infty .
\end{equation}
Let $h/J_F\to\infty$ with $0<h\le L/100$. There cannot be, along
this sequence, at least $\exp(hD)$ distinct integral ideals
$\fa_i$ prime to $S$ with
\begin{equation}\label{eq:targets}
 X\le N\fa_i\le2X,\qquad
 |c_F(\fa_i)|\ge X^{A_0}e^{-UD},\qquad 0\le U\le10^{-5}h .
\end{equation}
\end{lemma}

The constants in the proof depend only on $\pi$, on $S$ and on the
local data fixed at the places over $S$ and on the archimedean test function $\phi$, and not on $F$.

\begin{proof}
First partition the ideals in this dyadic interval into at most
$e^{CDJ_F}$ classes such that in each class, with representative
$\fa_0$, they have the form
\begin{equation}\label{eq:align}
    \fa_i=(\lambda_i)\fa_0,\qquad
                 e^{-C}\le|\lambda_i|_v\le e^C
                                  \quad(v\mid\infty).
\end{equation}
Indeed, writing $m=D/2$, Minkowski's convex body theorem applied to
a product of complex disks gives $\alpha_\fa\in\fa\setminus\{0\}$
with $|\alpha_\fa|_v\le C e^{CJ_F}(N\fa)^{1/m}$ at every complex
place, in the normalized squared absolute value. The integral ideal
$(\alpha_\fa)\fa^{-1}$ has norm at most $e^{CDJ_F}$. The number of such
ideals is at most $e^{CDJ_F}$ by $\zeta_F(2)\le\zeta(2)^D$. In
addition record the integer parts of the nonnegative logarithmic
deficits of the absolute values from the upper bounds. Their sum
is $O(DJ_F)$ since $|N_{F/\Q}\alpha_\fa|\ge N\fa$. Counting weak
compositions bounds the number of records by $e^{CDJ_F}$. Equal
records and equal auxiliary ideals give \eqref{eq:align} by division.
We can therefore retain $M=\lfloor e^{hD/2}\rfloor$ targets with
\eqref{eq:align}. Let $x_i$ have finite components that are pure
uniformizer powers of valuations prescribed by $\fa_i$, with unit
components equal to one, and infinite absolute values one. Then
$|x_i|_{\A_F}^{-1}=N\fa_i$.

Put $b=h/10^4$ and $Q_0=X^{1/8}e^{bD}$. We claim that for some
dyadic interval $[Q,2Q]$ there are $Qe^{-O_\pi(DJ_F)}$ usable
degree-one prime ideals of that norm, with
\begin{equation}\label{eq:Q}
          \log Q=\tfrac18\log X+bD+O_\pi(DJ_F).
\end{equation}
Write $d_F=\lvert\Delta_F\rvert$ and $H=DJ_F=D+\log d_F$. We use the explicit weighted estimate of Das--Kadiri--Ng \cite[pp.~1--3, (1.8), Corollary~1.4, (1.21)]{DKN}. They describe the earlier work of Lagarias and Odlyzko on p.~2. For the trivial extension $F/F$ every prime ideal is unramified and the sole conjugacy class has density one. Thus for $D\ge2$ and $\log y\ge729D(\log d_F)^2$,
\[
 \psi_F(y)=\sum_{\fp}\ \sum_{\substack{j\ge1\\(N\fp)^j\le y}}\log N\fp
 \ \ge\ y-\frac{y^\beta}{\beta}
            -175y\exp\bigl(-0.23\sqrt{\log y/D}\bigr).
\]
The term $y^\beta/\beta$ is omitted unless $\zeta_F$ has the
exceptional real zero of \cite[p.~2]{DKN}, in which case
$1-1/(4\log d_F)\le\beta<1$ and $\beta>1/2$.

We record the uniform bound $1-\beta\ge e^{-CH}$ when this zero
exists. Put $Z_F(s)=(s-1)\zeta_F(s)$ and $m=D/2$. The functional
equation and finite order follow from \cite[\S3.1, pp.~7--8]{HT}
for the trivial $\GL_1$ character. On $\Rea s=2$ use
$|\zeta_F(s)|\le\zeta(2)^D$. On $\Rea s=-1$ the discriminant
factor costs $d_F^{3/2}$ and each complex gamma quotient costs
$O((1+|\Im s|)^3)$ by the gamma recurrence. Thus on both edges
\[
 |Z_F(s)|\le e^{CH}(1+|\Im s|)^{3m+1}.
\]
Phragm\'en--Lindel\"of applied to $Z_F(s)/(s+3)^{2D+2}$ and then
Cauchy's estimate on circles of radius $1/4$ about $[1/2,1]$
give $|Z_F'(t)|\le e^{CH}$ throughout this real interval.
For our totally imaginary field the analytic class number formula \cite[Lecture~19, pp.~3--4 and~6, Theorem~19.12 on p.~8]{Sutherland} gives
\[
 Z_F(1)=\frac{(2\pi)^m h_F R_F}{w_F\sqrt{d_F}},
\]
where $h_F$ is the class number, $R_F$ the regulator and $w_F$
the number of roots of unity. In the unit log hyperplane take
$x_i=t_i-t_{i-1}$ for $1\le i\le m$, with $t_0=t_m=0$ and
$|t_i|\le1/2$ for $0<i<m$. This region has $|x_i|\le1$ and
volume one after dropping the last coordinate, by triangularity.
In any occupied translate, divide all units whose log vectors
lie there by one such unit. The ratios are algebraic integers
with every conjugate bounded by $e$, since the complex absolute
values are squared. The packing argument of
Section~\ref{sec:summation} bounds their number by $e^{CD}$.
Averaging over translations modulo the log lattice gives
$w_F/R_F\le e^{CD}$, counting all $w_F$ units above each lattice
point. This includes $m=1$ with zero-dimensional volume one.
Thus $h_F\ge1$ gives $Z_F(1)\ge e^{-CH}$. Since $Z_F(\beta)=0$,
the derivative bound proves the asserted separation.

Work uniformly for $DL/8\le\log y\le DL/4$. By \eqref{eq:scales}
we have $D\asymp\log L$, $J_F=o(L^{1/10})$ and $H=o(\sqrt L)$.
Thus $729D(\log d_F)^2=o(DL)$, and the exponential error above
is $o(ye^{-AH})$ for every fixed $A>0$. If $\beta$ occurs,
$-\log\beta\le2(1-\beta)$, so for $\log y\ge4$,
\[
 \frac{y^\beta}{\beta y}\le e^{-(1-\beta)\log y/2},
 \qquad
 y-\frac{y^\beta}{\beta}
 \gg y\min\{1,(1-\beta)\log y\}\gg ye^{-CH}.
\]
Consequently $\psi_F(y)\ge ye^{-CH}$ in either case, enlarging
the absolute constant.

For $\fp\mid p$ write $N\fp=p^{f_{\fp}}$. All terms with
$j f_{\fp}\ge2$ together weigh at most $D\sqrt y\log y$.
Indeed $p\le\sqrt y$, at most $D$ prime ideals lie over $p$,
and all powers of any one ideal in the sum weigh at most $\log y$.
This loss is $o(ye^{-AH})$ for each fixed $A>0$.
Only first powers of degree-one primes remain. Dividing their
total weight by $\log y$ gives a lower bound for their number.
Since $\log\log y=O(D)$, for some absolute $C_0$ we obtain
\[
 \#\{\fp:N\fp\le y,\ f_{\fp}=1\}\ge ye^{-C_0H}.
\]

Now set $r=\lceil(C_0+2)H/\log 2\rceil$ and $y=2^rQ_0$.
As $b\le L/10^6$ and $r=O(H)$, this $y$ lies in the stated
range. At most $DQ_0=o(ye^{-C_0H})$ prime ideals have norm
at most $Q_0$. The intervals $(Q,2Q]$ with $Q=2^jQ_0$,
$0\le j<r$, partition $(Q_0,y]$ and their left endpoints
sum to less than $y$. Hence one contains at least
$\tfrac12 Qe^{-C_0H}$ degree-one prime ideals. It has
$0\le\log(Q/Q_0)\le r\log 2=O(H)$, as required in \eqref{eq:Q}.

Apply the alignment argument also to the prime ideals in the chosen
interval and retain a single class. There are still
$Qe^{-O_\pi(DJ_F)}$ primes, and there are generators
$\xi_\fq$ with $(\xi_\fq)=\fq\fj$, $N\fj\le e^{CDJ_F}$, whose
archimedean absolute values have bounded coordinatewise ratios.
Discard the primes over $S$, the primes in the different, the
divisors of $\fj$ and the divisors of the targets, including
$\fa_0$. Also discard the primes for which two $\lambda_i$ agree
up to sign modulo $\fq$. The last condition requires a prime
divisor of one of the nonzero integral ideals
$(\lambda_i\pm\lambda_j)\fa_0$ for $i\ne j$, of norm at most
$e^{CD}X$. Each such ideal has $O(1)$ prime factors of norm $\asymp Q$
by \eqref{eq:Q}. The same argument for divisors of the targets bounds
their total cost by $O(M)$, and the other fixed exclusions have
logarithmic norms $O_\pi(DJ_F)$. Thus the exclusions cost at most
$O(M^2)$ plus the fixed exclusions, negligible because
$M^2\le X^{1/100}$. Write $\mathcal Q$ for the surviving set.
The residues of the $\lambda_i$ are distinct up to sign at every
$\fq\in\mathcal Q$.

Choose phases $\epsilon_i$ so that the term at $\gamma=1$ in
$\epsilon_i G_\fq(x_i)$ is nonnegative. The term at $\gamma=-1$
agrees with it. Together they contribute
$(1-2/(q-1))|c_F(\fa_i)|$. For $\gamma\ne\pm1$, a term from either
positive projector in \eqref{eq:qtest} requires
$\fq\mid(\gamma\mp1)\fa_i$, a nonzero integral ideal when the
coefficient is in its support. In an archimedean box its logarithmic
norm is at most $\log X+O(D)+\sum_v |k_v|$. For each $\gamma$,
divide this expression by $\log Q$ to count possible $\fq$.
The subtracted part of \eqref{eq:qtest} costs $O(1/q)$ per $\fq$,
and there are at most $2DQ$ primes in the dyadic interval.
Applying the original-coefficient version of \eqref{eq:envelope}
with $Z\asymp X$ and its extra box weight bounds all the off-diagonal
terms by $e^{C_\pi DJ_F}MX$. Here $\log(1+\log X)=O(D)$.
Consequently
\begin{equation}\label{eq:lower}
 \left|\sum_{\fq\in\mathcal Q}\sum_i\epsilon_iG_\fq(x_i)\right|
 \ge e^{-C_\pi DJ_F}QM X^{A_0}e^{-UD}-e^{C_\pi DJ_F}MX .
\end{equation}

On the dual side of \eqref{eq:sum}, put
$\gamma=\lambda_i\xi_\fq^{-d}\beta$. The integral ideal entering
the coefficients is
\begin{equation}\label{eq:common}
 (\gamma)\fa_i^{-1}\fc\fq^d
           =(\beta)\fa_0^{-1}\fc\fj^{-d}=(\beta)\fj_0.
\end{equation}
Here $\fj_0$ is independent of $i,\fq$ and has valuation zero
at every retained $\fq$. The shell $-d$ at $\fq$ forces
$\ord_\fq\beta=0$. On this support the Kloosterman argument becomes
$\lambda_i z_{\beta,\fq}$ with $z_{\beta,\fq}$ a fixed nonzero
multiplier times the reduction of $\beta$, using simultaneous
inversion if the local transform uses that convention. The
prescribed bad-place phases separate into factors in $i$, $\fq$
and $\beta$, since they are multiplicative unit characters.
The support conditions at these places are independent of $i,\fq$
by \eqref{eq:common}. The bad-shell magnitude factors are at most
one.

Fix one $\xi_\circ$ and set $t_v=|\beta|_v|\xi_\circ|_v^{-d}$.
In \eqref{eq:envelope} this gives
\[
 Z=\frac{N\fc\,(N\fq_\circ)^{15}}{N\fa_0}
       = e^{O_\pi(DJ_F)}Y,\qquad Y=Q^{15}/X .
\]
The factors $N\fj$ cancel. The remaining archimedean ratios
are bounded coordinatewise. For each $v$ choose the inversion line
$\sigma_v\in\{u,3\}$ using only the common $t_v$, and partition the
$\beta$-sum by the vector $(\sigma_v)_{v\mid\infty}$. In each part,
fix this vector and the Mellin frequencies $(\tau_v)_{v\mid\infty}$
before estimating the kernel moment. The multiplier from $\lambda_i$
then separates as $\prod_v|\lambda_i|_v^{-\sigma_v-i\tau_v}$,
independent of $\beta$ within the part and bounded by $e^{CD}$. The
multiplier from $\xi_\fq/\xi_\circ$ and the factor $q^{-8}$ can be
bounded outside the sum over $i$. The factor $|x_i|^{-1}=N\fa_i$
can be included in its weights after extracting $2X$. The nonnegative
envelope bounds hold on each part by restriction. The $2^{D/2}$ line
choices and the product of the $L^1$ norms of the Mellin transforms
cost $e^{C_\pi D}$. In each part it suffices to estimate
\begin{equation}\label{eq:kernel}
 \sum_{\substack{\fq,\beta\\ \ord_\fq\beta=0}}w_\beta
          \left|\sum_i d_i\mathcal K_q(\lambda_i z_{\beta,\fq})\right|,
 \qquad w_\beta=|c_F^\vee((\beta)\fj_0)|E(t),\quad |d_i|\le1,
\end{equation}
with outside factor $e^{C_\pi DJ_F}XQ^{-8}$. The $d_i$ may vary
with the Mellin variables, since the estimate is uniform over their
unit disk.

For each $\fq$ group $w_\beta$ with $\ord_\fq\beta=0$ by the unit
residue $z$, writing the resulting mass as $P_\fq(z)$ on
$\F_q^\times$. For the nonnegative envelope upper bounds one may
drop this valuation restriction. Equation \eqref{eq:envelope} gives
\begin{equation}\label{eq:collisions}
 \sum_{\fq,z}P_\fq(z)\le e^{C_\pi DJ_F}QY,\qquad
 \sum_{\fq,z}P_\fq(z)^2
       \le e^{C_\pi DJ_F}(QY^{1+u}+Y^2).
\end{equation}
For the second bound the diagonal uses $r=2$ in
\eqref{eq:envelope}. For distinct $\beta,\beta'$ the collision
requires $\fq\mid(\beta-\beta')\fj_0$, a nonzero integral ideal.
In boxes $k_v,k_v'$ its logarithmic norm is at most
$\log Z+O(D)+\sum_v(|k_v|+|k_v'|)$. Count primes as before and
apply the first-moment envelope to each variable with the extra
box weight. This yields the $Y^2$ term.

Set $k=\lceil L/h\rceil$. If $T_\fq(z)=\sum_i
d_i\mathcal K_q(\lambda_i z)$, H\"older gives
\[
 \sum P|T|\le(\sum P)^{1-1/k}(\sum P^2)^{1/(2k)}
                                  (\sum |T|^{2k})^{1/(2k)}.
\]
Using \eqref{eq:highmoment} and at most $2DQ$ twisting primes,
the last moment before taking the root is bounded by
$e^{O(D)}(Ck)^{2k}(Q^2M^k+Q^{3/2}M^{2k})$.
Divide the resulting bound for \eqref{eq:kernel} by $QYM$.
Equations \eqref{eq:collisions} give
\[
 e^{C_\pi DJ_F}(Ck)
    \left[(1+Q/Y^{1-u})(M^{-k}+Q^{-1/2})\right]^{1/(2k)} .
\]
Since $b=h/10^4$ and $h/J_F\to\infty$, \eqref{eq:Q} gives
$Q\ge X^{1/8}$ eventually, hence $Y\ge Q^7$ and
$1+Q/Y^{1-u}\le2Q^{3/10}$. Moreover
$k\log M\ge DL/2-O(k)>\tfrac12\log Q$ for large $L$,
so the bracket gives $O(Q^{-1/(10k)})$. The factor $Ck$ is
absorbed because $\log k=O(D)$. Restoring $XQ^{-8}$ and using
$XQ^{-8}Y=Q^7$, we obtain the upper bound
$e^{C_\pi DJ_F}QM\,Q^{7-1/(10k)}$ for the left side of
\eqref{eq:lower}.

Comparison with \eqref{eq:lower} implies
\[
       X^{A_0}e^{-UD}\le e^{C_\pi DJ_F}
                    \left(X/Q+Q^{7-1/(10k)}\right).
\]
Since $k\le 2L/h$, we have $\log Q/(10k)\ge Dh/160$
eventually. By \eqref{eq:Q}, division by $X^{A_0}$ gives
\[
 e^{-UD}\le e^{C_\pi DJ_F}
          \left(e^{-hD/10^4}+e^{(7/10^4-1/160)hD}\right).
\]
Both terms are $o(e^{-UD})$ by $U\le10^{-5}h$ and $h/J_F\to\infty$,
proving the lemma.
\end{proof}

\section{Towers and the finite endpoint}
\label{sec:tower}

\subsection{Prescribed splitting and bounded residue degree}
Let $S$ be the fixed analytic bad set. For any finite prescribed
splitting set $S'$ containing $S$, take distinct primes $\ell_j$
congruent to $-1$ modulo $8\prod_{p\in S',\,p>2}p$ by
\cite[Theorem 1.3]{PNT}.
With $g_0$ odd, set $K=\Q(\sqrt{\prod_{j=1}^{g_0}(-\ell_j)})$.
Every prime of $S'$ splits in the imaginary quadratic field $K$,
since each $-\ell_j$ is a square at the specified primes and is
$1\bmod 8$. The compositum of the fields $\Q(\sqrt{-\ell_j})$
is elementary abelian over $K$ of rank $g_0-1$, and unramified
at all finite places over $K$. Indeed at each ramified rational
prime exactly one of the quadratic factors ramifies, so the inertia
group of the compositum maps injectively to the quadratic quotient
defining $K$.

The maximal unramified pro-$2$ group over $K$ has generator rank
$g\ge g_0-1$ and relation rank at most $g+1$ by Shafarevich's
inequality for imaginary quadratic fields \cite[introduction, pp.~1--2]{HMR2}.
In a minimal presentation the original relators have Zassenhaus
degree at least two \cite[Lemma~3.5(i)]{Ershov}. For a pro-$2$
presentation on $g$ generators with relator degrees $d_i$, even
when the presentation ceases to be minimal, the group is infinite
if $1-gt+\sum_i t^{d_i}<0$ for some $0<t<1$
\cite[\S3.1, Theorem 3.1]{Ershov}.
Killing both Frobenius elements above a split
rational prime adds cost at most $2t$. With $g_0$ sufficiently
large we obtain an infinite unramified pro-$2$ tower over $K$
with complete splitting at $S'$. Every layer $F$ has
\begin{equation}\label{eq:rootdisc}
                   |\Delta_F|^{1/D}=|\Delta_K|^{1/2}.
\end{equation}
Finite quotients of arbitrarily large order and subgroup chains
of index two in finite $2$-groups supply layers of each degree
$D=2^j$ for $j\ge1$, with a tower of quadratic extensions
from $\Q$ to each chosen layer.

We also need a version with many specified rational primes. Fix
$B\ge0$, put $t=e^{-10^9(B+1)}$, and choose $K$ as above with
$S'=S$ and $g>10/t+10|S|+10$. For $R$ distinct target primes
outside $S$ and the ramified primes of $K$, let $P$ be the least
power of two at least $\log(4R)/|\log t|$, with $P\ge1$.
Impose order dividing $P$ on each Frobenius above the targets,
at most $2R$ elements. The equation $x^{2^j}=1$ costs at
most $t^{2^j}$ in the Golod--Shafarevich inequality, since
$x^{2^j}-1=(x-1)^{2^j}$ in the group algebra in characteristic
two. For the depth inequality see \cite[Proposition~1.2(i)]{HMR}.
The resulting polynomial is bounded above by
\[
        1-gt+(g+1)t^2+2|S|t+2Rt^P<0 .
\]
Here $2Rt^P\le1/2$, and the rank assumption and the smallness of
$t$ give the strict inequality. Thus the tower remains infinite
and \eqref{eq:rootdisc} still holds. At any target prime the
residue degrees over $K$ are lengths of Frobenius orbits on cosets
of the stabilizer of a layer, and divide $P$, also for nonnormal
layers. The degree over $\Q$ at the initial step is at most two.
Since the extensions are unramified there, every layer has at
least $D/(2P)$ prime ideals above each target.

\subsection{A fixed prime}
Suppose $8\theta_p=A_0$. Make the component unramified by the
Dirichlet twist described in Section~\ref{sec:summation} if
necessary, and choose $S$ away from $p$. Apply the completely split
tower construction with $S'=S\cup\{p\}$. In a degree $D$ layer
let $\fp_1,\ldots,\fp_D$ be the primes over $p$. For an integer
$m\to\infty$ take ideals
\[
                \fa=\prod_{i=1}^D\fp_i^{n_i},
              \qquad n_i\ge0,\qquad \sum_i n_i=mD .
\]
Their norm is $X=p^{mD}$ and \eqref{eq:positive} gives
$c_F(\fa)\ge X^{A_0}$. There are at least $m^{D-1}$ such ideals:
choose the first $D-1$ exponents freely in $\{0,\ldots,m-1\}$
and the last one is nonnegative. Put $L=m\log p$ and choose
$D$ to be the least power of two at least $\log L$.
By \eqref{eq:rootdisc}, $J_F$ is constant. With
$h=(\log m)/8$ and $U=0$ the hypotheses of
Lemma~\ref{lem:targets} hold, since $(D-1)\log m\ge hD$ for $D\ge2$.
This contradiction proves Theorem~\ref{thm:finite}, including the
ramified complementary case by invariance of the real exponent
under unitary character twisting.

\subsection{The number of primes with bounded defect}
For a fixed $\pi$ define
\[
                     \delta_p=(7/8-8\theta_p)\log p .
\]
We claim
\begin{equation}\label{eq:defectcount}
             \#\{p:\delta_p\le B\}\le
                  \exp(C_\pi\exp(CB))\qquad (B\ge0)
\end{equation}
for suitable constants with $C$ absolute. In particular the set
is finite for every fixed finite threshold, and
$p^{\theta_p-7/64}=e^{-\delta_p/8}\to0$ as $p\to\infty$.

Suppose first that there are arbitrarily many such primes for one
fixed $B$. Exclude the bad set, the primes ramified in the initial
$K$, and the primes at most $e^{B/A_0}$, so that the remaining
primes are complementary. Choose $R$ of them and let $p_*$ be the
largest. Apply the bounded-residue-degree tower construction for
these targets. At each prime ideal $\fp$ above a target,
\[
 c_F(\fp^j)\ge(N\fp)^{A_0 j}e^{-2PBj}
\]
because $f_v\delta_p\le2PB$. Form the monomials of degree $D$
in the at least $RD/(2P)$ available prime ideals. Their number is
at least
\[
 \binom{\lfloor RD/(2P)\rfloor+D-1}{D}
              \ \ge\ (R/(3P))^D
\]
for large $R$, using $D!\le D^D$. Multiply each by the $D$th
power of one fixed prime ideal above $p_*$. Multiplication by
this fixed ideal is injective. Even when that prime already
occurs, apply the local inequality to the combined exponent.
The resulting ideals satisfy
\[
        p_*^D\le N\fa\le p_*^{4PD},\qquad
        c_F(\fa)\ge(N\fa)^{A_0}e^{-4PBD}.
\]
The fixed factor keeps the logarithm of the norm at least
$D\log p_*$ regardless of how far apart the rational targets are.

Take $D$ to be the least power of two at least
$\log(eP\log p_*)$. There are $O(PD\log p_*)$ dyadic norm
intervals and the logarithm of this number is $O(D)$.
Since $\log(3P)=o(\log R)$, one interval $[X,2X]$ contains at least
$\exp((D/2)\log R)$ targets for large $R$. With $L=(\log X)/D$,
\[
 \log p_*-O(1)\le L\le4P\log p_*,\qquad P\ll\log R\ll\log p_* .
\]
In particular $\log L$ lies between $\log\log p_*-o(1)$
and $\log\log p_*+\log P+O(1)$, with
$\log P\le\log\log p_*+O(1)$. The prescribed rounding
therefore satisfies \eqref{eq:scales}, and $J_F=J_K$ is fixed
for fixed $B$. Take $h=(\log R)/200$, $U=4PB$.
Once $\log R/(B+1)$ is sufficiently large the rounding of $P$
gives
$P\le 4\log R/(10^9(B+1))$, hence
$U\le 1.6\cdot10^{-8}\log R<10^{-5}h$.
We also have $h\le L/100$ eventually. Lemma~\ref{lem:targets}
excludes these targets, proving finiteness.

For the cardinality bound, choose $g_0$ to be the first odd integer
sufficient to ensure $g>10/t+10|S|+10$, and use the first $g_0$
primes in the fixed progression. The sum of their logarithms is
$O_\pi(g_0\log(2g_0))$ by \cite[Theorem 1.3]{PNT} in that
fixed progression. Thus
\[
                   J_K\le C_\pi\exp(C_0B)
\]
with $C_0$ absolute. Also $J_K\gg e^{10^9(B+1)}$, since
$|\Delta_K|$ is the product of the $g_0$ primes. The initial
ramified exclusions number $g_0$, and the number of small exclusions
is at most $e^{B/A_0}$. If $\log R=O_\pi(J_K^{10})$ failed for
the remaining primes, there would be a sequence with
$\log R/J_K^{10}\to\infty$. It has $\log R/(B+1)\to\infty$.
The degree rounding and the estimates on $P$ above therefore
continue to apply. Since $L\ge\log R-O(1)$ and $J_F=J_K$, it has
$L/J_F^{10}\to\infty$ and $h/J_F\to\infty$. The constants
$C_\pi$ in Lemma~\ref{lem:targets} are independent of $K$ and
$B$, because the local types at the split bad set are fixed and
the field losses depend only on $DJ_F$. The lemma gives the same
contradiction. This proves \eqref{eq:defectcount} after increasing
the constants. In the polyhedral cases $\delta_p=A_0\log p$,
which gives finiteness and the same cardinality estimate directly.

\subsection{Standard coefficients}
The local standard $L$-factor has at most two parameters, each
of absolute value at most $p^{\theta_p}$. This also covers
ramified factors of degree zero or one. Multiplicativity gives
\[
 \frac{|\lambda_\pi(n)|}{n^{7/64}}
       \le\prod_{p^j\parallel n}(j+1)e^{-j\delta_p/8}.
\]
By Theorem~\ref{thm:finite} every $\delta_p>0$, and by the
bounded-defect result $\delta_p\to\infty$. At every prime with
$\delta_p\ge16\log 2$, the inequality
$\log(j+1)\le j\log 2$ bounds its factor by $e^{-j\delta_p/16}$.
At the finitely many other primes
$\sup_{j\ge0}(j+1)e^{-j\delta_p/16}<\infty$. Hence
\begin{equation}\label{eq:coefficientloss}
 \frac{|\lambda_\pi(n)|}{n^{7/64}}
 \le C_\pi\exp\left(-\tfrac1{16}
                         \sum_{p^j\parallel n}j\delta_p\right).
\end{equation}
A bounded sum in the exponent permits only finitely many primes
and then only finitely many exponents, by positivity. Thus the
right side tends to zero as $n\to\infty$, proving
Theorem~\ref{thm:coeff}.

The same estimate gives the cardinality bound
\[
 \#\{n\ge1:|\lambda_\pi(n)|\ge e^{-B}n^{7/64}\}
                       \le \exp(C_\pi\exp(CB))\qquad(B\ge0).
\]
Indeed the positive defects have positive infimum for fixed $\pi$,
so at most $O_\pi(B+1)$ prime factors with multiplicity can occur.
All their primes lie in the set \eqref{eq:defectcount} with threshold
$16(B+\log C_\pi)$. Counting lists of length $O_\pi(B+1)$ from
that set proves the asserted bound after enlarging constants.
For negative thresholds the sublevel-set bounds follow by
monotonicity from threshold zero. In the coefficient bound the set
is empty if $e^{-B}>C_\pi$ by \eqref{eq:coefficientloss}.

\section*{Declaration of generative AI assistance}

The author used Claude (Anthropic) and ChatGPT/Codex (OpenAI) as research and
software-assistance tools for exploratory mathematics, drafting, manuscript
organization, citation checking and language editing. The author reviewed and
approved the final manuscript and accepts full responsibility for its
contents.

\end{document}